\documentclass[11pt,reqno]{amsart}
\newif\ifanonymous
\anonymousfalse
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,tabularx}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.65in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={First and second moments of fixed-order character L-functions over function fields and the rational numbers}}
\ifanonymous\else\hypersetup{pdfauthor={Ziwei Hong}}\fi
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\N}{\mathrm N}
\newcommand{\X}{\mathcal X}
\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}

\newcommand{\cO}{\mathcal O}
\newcommand{\one}{\boldsymbol{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\half}{\tfrac12}
\newcommand{\wh}{\widehat}
\newcommand{\bs}{\mathfrak b}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fd}{\mathfrak d}
\newcommand{\fc}{\mathfrak c}
\newcommand{\cech}{\v{C}ech}
\newcommand{\dfl}{David--Florea--Lal\'in}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}
\newtheorem{proposition}{Proposition}[section]

\newtheorem{conjecture}[proposition]{Conjecture}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\allowdisplaybreaks[1]
\begin{document}
\title[Moments of fixed-order character $L$-functions]{First and second moments of fixed-order character $L$-functions over function fields and the rational numbers}
\ifanonymous\else
\author{Ziwei Hong}
\address{School of Mathematical Sciences, Renmin University of China, Beijing 100872, China}
\address{School of Mathematics and Statistics, UNSW Sydney, Sydney NSW 2033, Australia}
\email{hongziwei@live.com}
\fi
\begin{abstract}
We survey first and absolute second moments of Dirichlet $L$-functions of orders two, three, four and six over $\F_q(T)$ and $\Q$, with a comparison to Hecke families. We first identify the family, its multiplicities and the height. We then derive the equivalence between character Poisson summation and the functional equation with Gauss sums, using coefficient extraction over function fields and Mellin inversion over number fields. This comparison separates the effect of imprimitive characters from the arithmetic of higher Gauss sums. For first moments we trace secondary terms to the squarefree sieve and to the order of poles after averaging. For second moments we compare the diagonal conditions and the uniformity available in a twist. We deduce lower bounds of order $X\log X$ for two non-Kummer families and propose explicit leading constants for higher-order rational moments.

\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Why does the quadratic first moment have a logarithm in its main term, while the quartic first moment over $\Q$ has one at order $X^{3/4}$? Over a function field, why can two cubic families with central values of constant mean have first moments differing by a factor of the genus? The first question concerns the order of a pole. The second can already be answered by counting characters. Separating these two sources of logarithms is essential for comparing moments across fields.

Write $L_\chi=L(1/2,\chi)$, with the base field understood, and let $w_\chi$ be a nonnegative weight of finite support. We consider the sums
\begin{equation}\label{momdef}
 M_1=\sum_\chi w_\chi L_\chi,\qquad
 M_2=\sum_\chi w_\chi |L_\chi|^2,\qquad
 T_2=\sum_\chi w_\chi L_\chi^2.
\end{equation}
For real characters $M_2=T_2$. In a cubic family the respective expansions involve $\chi(ab^2)$ and $\chi(ab)$. The condition $ab^2=\text{cube}$ admits every pair $a=b$. The condition $ab=\text{cube}$ admits $a=b$ only for cubes $a$. Consequently a logarithm coming from all equal pairs in the absolute moment need not appear in the square without conjugation.

The random matrix models of Keating and Snaith \cite{KS} and the moment recipe of Conrey, Farmer, Keating, Rubinstein and Snaith \cite{CFKRS} provide a useful reference point. After division by the family size, the symplectic prediction for the $k$th moment in a quadratic family has logarithmic degree $k(k+1)/2$. The unitary prediction for the $2k$th absolute moment has degree $k^2$. Thus a cubic polynomial in $\log X$ is natural for the quadratic second moment, whereas the unitary model suggests a single logarithm for $M_2$. These predictions concern the main scale. They leave open the sign, periodicity and even the existence of a particular power-saving secondary term.

The method of comparison has three steps. First we specify the local character choices and the height in Section~\ref{families}. Next we compare Florea's Poisson formula \cite{Flo} with \cech's functional equation \cite{C1,C2} in Section~\ref{duality}. Both keep the Fourier coefficients at nonunit frequencies when an interchange of summation introduces imprimitive characters. Finally we ask how far one must continue the resulting moment series to separate the contribution of a pole from the remainder.

The two base fields are treated in the same order. Sections~\ref{ffone} and~\ref{fftwo} examine first and absolute second moments at fixed degree over $\F_q(T)$. Sections~\ref{qone} and~\ref{qtwo} treat the corresponding conductor averages over $\Q$. Tables~\ref{firsttab} and~\ref{tabtwo} compare their first and second moments, respectively. Section~\ref{hecke} considers what changes when both sums run over ideals. Section~\ref{nonv} relates the uniformity in twists to nonvanishing. Section~\ref{conjectures} uses the family counts and the two diagonal calculations to formulate predictions and open questions.

All formulas concern sums unless a normalizing denominator is displayed. We distinguish asymptotics from bounds of the correct order and identify unpublished assertions separately. The proof in Section~\ref{lb} uses a publicly available twisted first moment.

\section{Families, parameters and heights}\label{families}

Three choices enter a moment. Which characters are admitted? How often is each character counted? Which height is constrained? We start with conductors, then describe the residue-symbol parameters that realize these choices. This will allow us to change the field used for a calculation while keeping the original average fixed.

\subsection{The conductor restriction}
For $r\in\{3,4,6\}$ and $c>1$ coprime to $r$, let $\X_r(c)$ consist of the primitive Dirichlet characters of exact order $r$ modulo $c$ such that
\begin{equation}\label{powers}
              \cond(\chi^j)=c\qquad (1\le j<r).
\end{equation}
For $(c,r)>1$ put $\X_r(c)=\varnothing$. In the tame case considered here $c$ is squarefree. At $p\mid c$ the local character has order $d_p\mid r$, and the prime disappears from the conductor of $\chi^j$ exactly when $d_p\mid j$. Thus \eqref{powers} is automatic for $r=3$. For $r=4$ one has to test the square, and for $r=6$ the square and cube suffice. For example, multiplying a quartic character of prime conductor by a quadratic character of a different prime conductor preserves global order four but violates \eqref{powers}.

The same convention applies to the high-order non-Kummer families over $\F_q[T]$. We write $|f|=q^{\deg f}$ for monic $f$ and use $P$ for a monic irreducible polynomial. Fix an odd prime power $q\equiv-1\pmod r$. Write $\cC_r(g)$ for the primitive order-$r$ family satisfying \eqref{powers}, with the conductor polynomial in place of $c$, and with
\begin{equation}\label{height}
 \deg\cond(\chi)=2+\frac{2g}{r-1},\qquad g\equiv0\pmod{r-1}.
\end{equation}
Here $g$ is the genus of the cyclic cover. Indeed, a prime of degree $d$ supporting such a local component satisfies $r\mid q^d-1$, so $d$ is even. Each component is trivial on $\F_q^\times$, since $r$ divides $(q^d-1)/(q-1)$. The place at infinity is unramified, and Riemann--Hurwitz gives \eqref{height}.

Over $\F_{q^2}$ each such prime splits into two conjugate factors. A squarefree monic parameter $F$ over $\F_{q^2}$, with $(F,F^\sigma)=1$ for the nontrivial constant field automorphism $\sigma$, selects one factor above each conductor prime. The residue symbol on base-field polynomials gives the character. Conjugate choices give the two faithful local characters, since $\varphi(r)=2$ for the three orders considered here. See \cite{DFL,Lin,HNV}. The parameter degree is half the conductor degree.

\begin{table}[ht]
\caption{Scales for the function-field sums. The fixed factor $q^2$ in the last three conductor norms is retained in local constants.}\label{scales}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Family & Restriction & Conductor degree & $X$\\
\midrule
$\cH_{2g+1}$, quadratic & $q$ odd & $2g+1$ & $q^{2g+1}$\\
$\cC_3(g)$ & $q\equiv-1\bmod3$ & $g+2$ & $q^g$\\
$\cC_4(g)$ & $q\equiv-1\bmod4$ & $2g/3+2$ & $q^{2g/3}$\\
$\cC_6(g)$ & $q\equiv-1\bmod6$ & $2g/5+2$ & $q^{2g/5}$\\
\bottomrule
\end{tabular}
\end{table}

Here $\cH_j$ denotes the monic squarefree polynomials of degree $j$. In the last three rows of Table~\ref{scales}, set $Y=q^2X$. The number of characters is asymptotic to $c_qY$, where
\begin{equation}\label{cq}
 c_q=(1-q^{-2})\!
 \prod_{\deg P\ {\rm odd}}\!(1+|P|^{-2})^{-1}
 \prod_{\deg P\ {\rm even}}\!\frac{1+2|P|^{-1}}{(1+|P|^{-1})^2}.
\end{equation}
To see the origin of this constant, form the product
$\prod_{2\mid\deg P}(1+2u^{\deg P/2})$. Its coefficient of $u^j$ counts the choices of $F$ of degree $j$. Divide by the generating function for squarefree monic polynomials over $\F_{q^2}$, namely $(1-q^2u^2)/(1-q^2u)$. The remaining product converges absolutely for $|u|<q^{-1}$. At $u=q^{-2}$ the factors over odd and even degrees give the two products in \eqref{cq}. Removing the simple pole also gives a power saving in the count. Imposing coprimality with a fixed $h$ multiplies the leading coefficient by
\begin{equation}\label{density}
 \rho(h)=\prod_{P\mid h}\kappa_P,\qquad
 \kappa_P=\begin{cases}1,&\deg P\ \text{odd},\\
 (1+2/|P|)^{-1},&\deg P\ \text{even}.\end{cases}
\end{equation}
This density will enter both moments.

\subsection{Power-free parameters and squarefree conductors}\label{parameters}

The natural parameter for an $r$th power residue symbol is an $r$th-power-free ideal. To see this, work away from a fixed exceptional set $S$ containing the primes above $r$, and fix the supplementary local data in the reciprocity law. For a prime $\fp$ outside $S$ the symbol with denominator $\fp^e$ is the $e$th power of the symbol with denominator $\fp$ on units. Reducing $e$ modulo $r$ leads to the unique decomposition
\begin{equation}\label{powerfree}
 \fa=\fa_1\fa_2^2\cdots\fa_{r-1}^{r-1},\qquad
 \mu_K^2(\fa_1\fa_2\cdots\fa_{r-1})=1
\end{equation}
of an $r$th-power-free ideal. Removing an $r$th power preserves the symbol on units. If one starts with an imprimitive series, the Euler factors at the removed primes must still be accounted for.

For a symbol of order $r$ at $\fp$, the local order at exponent $e$ is $r/(r,e)$. Each $1\le e<r$ contributes precisely $\fp$ to the tame conductor. Thus the conductor outside $S$ is $\rad(\fa)=\prod_j\fa_j$, even when $\fa$ has repeated factors. The reduced parameter is squarefree in the quadratic case, cubefree in the cubic case, fourth-power-free in the quartic case and sixth-power-free in the sextic case. Table~\ref{exponents} separates the exponents for a reduced parameter from those preserving the conductor under all the powers in \eqref{powers}.
\begin{table}[htbp]
\caption{Positive exponents at a tame prime. The middle column describes parameters for residue symbols. The last column imposes the extra condition \eqref{powers}.}\label{exponents}
\centering\small
\begin{tabular}{@{}cll@{}}
\toprule
$r$ & $r$th-power-free parameter & Exponents coprime to $r$\\
\midrule
$2$ & $1$ & $1$\\
$3$ & $1,2$ & $1,2$\\
$4$ & $1,2,3$ & $1,3$\\
$6$ & $1,2,3,4,5$ & $1,5$\\
\bottomrule
\end{tabular}
\end{table}

Squarefree parameters give a convenient subfamily by setting $\fa_j=\cO_K$ for $j>1$. There is then one ideal variable, its norm measures the tame conductor, and the corrections at repeated primes disappear from the target coefficients. For $r>2$ this is a choice made to simplify the parametrization. The residue-symbol construction works throughout \eqref{powerfree}. In particular a cubic prime with exponent two supplies the conjugate of the character supplied by exponent one. In order four, exponent two supplies a quadratic component. For composite $r$ the order of the global character also has to be checked if exact order is required.

\subsection{Two calculations of the same rational moment}\label{twocalc}
For a fixed family of Dirichlet characters one may calculate over $\Q$ or use an auxiliary number field. Here is an exact change of variables. For $r=3,4,6$ let $K_r=\Q(\mu_r)$, so $K_3=K_6=\Q(\sqrt{-3})$ and $K_4=\Q(i)$. Write $\mathcal A_r$ for the squarefree ideals of $\cO_{K_r}$ prime to $r$, of norm greater than one, satisfying $(\fa,\overline{\fa})=1$. Fix the identification of the roots of unity with complex roots. For any finitely supported weight $w$ and any function $F$ of a Dirichlet character,
\begin{equation}\label{changefield}
 \sum_{c>1} w(c)\sum_{\chi\in\X_r(c)} F(\chi)
 =
 \sum_{\fa\in\mathcal A_r}w(\N\fa)
       F\left(n\mapsto\left(\frac{n}{\fa}\right)_r\right).
\end{equation}
Indeed, $p\mid c$ must split in $K_r$. The two primes above $p$ induce inverse symbols on rational integers and exhaust the $\varphi(r)=2$ local choices. The coprimality condition selects at most one of these primes and excludes inert primes. The Chinese remainder theorem gives the bijection. In the cubic case one could alternatively fix one prime over each split $p$ and give it exponent one or two. The squarefree encoding uses the conjugate prime to record the second choice. Its norm remains $p$ in either case.

Taking $F(\chi)=L(\half,\chi)$ or $|L(\half,\chi)|^2$ now gives two ways to calculate each moment. The rational formulation makes conductor counting transparent. The ideal formulation gives access to reciprocity and the functional equations of Gauss sum series. In both calculations the inner Dirichlet series runs over positive rational integers. For example, where the series converges absolutely it is
\[
 \sum_{n\ge1}\left(\frac{n}{\fa}\right)_r n^{-s}.
\]
Replacing this sum by a sum over all integral ideals of $K_r$ defines the Hecke problem of Section~\ref{hecke}. The distinction lies in the coefficients and averaging measure. The field used to perform an intermediate calculation is a matter of convenience. The same freedom underlies the passage from $\F_q$ to $\F_{q^2}$ above.

\section{Poisson summation, functional equations and moment series}\label{duality}

There are two summations in a first moment. Transforming an individual character sum interchanges its original and dual frequencies. Averaging over the family then produces a series in the height variable, whose poles control the moment. These steps involve different continuation questions. We first treat the transformation at a fixed modulus, and then turn to the average.

\subsection{Fourier inversion and fixed-degree sums over function fields}\label{ffdual}

For a nonprincipal character on $\F_q[T]$ write
\[
 \cL(v,\chi)=\sum_{f\ {\rm monic}}\chi(f)v^{\deg f},
 \qquad L_q(w,\chi)=\cL(q^{-w},\chi).
\]
The sum is a polynomial. This finiteness permits exact splitting at the central degree and makes it possible to keep track of the terms at the point of truncation. We use the usual convention of extending characters by zero away from the units.

A character introduced by interchanging two sums need not be primitive, even if the original average runs only over primitive characters. In the hyperelliptic ensemble, for instance, the coefficient index $f$ in $L_q(w,\chi_D)$ is unrestricted. Quadratic reciprocity turns $\chi_D(f)$ into $\chi_f(D)$ when $q\equiv1\bmod4$. A repeated prime of $f$ can make the latter character imprimitive. Florea's Poisson formula \cite[Proposition 3.1]{Flo} handles these moduli directly. We give the generating function form of the same calculation to compare it with \cech's functional equation in Section~\ref{cechfe}.

Let $f\in\F_q[T]$ be monic of degree $n\ge1$ and let $\chi$ be any character modulo $f$. Write $\mathcal M_m$ for the monic polynomials of degree $m$. Choose a nontrivial additive character $\psi$ of $\F_q$ and set $e(x)=\psi([T^{-1}]x)$, using the expansion at infinity. Put
\[
 G_f(V,\chi)=\sum_{A\bmod f}\chi(A)e(AV/f),\qquad
 A_m=\sum_{g\in\mathcal M_m}\chi(g),\qquad
 B_j=\sum_{V\in\mathcal M_j}G_f(V,\chi).
\]
We take $A_m=B_m=0$ for $m<0$. The $G_f(V,\chi)$ are the unnormalized discrete Fourier coefficients of $\chi$ on the additive group of $\F_q[T]/(f)$. For $j\ge n$ one has $B_j=0$ since the sum of $G_f(V,\chi)$ over a complete residue system is $|f|\chi(0)=0$. Define
\[
 \mathcal K_f(z,\chi)=\sum_{j=0}^{n-1}B_jz^j,\quad
 \lambda=\chi|_{\F_q^\times},\qquad
 \gamma_\lambda=\sum_{a\in\F_q^\times}\overline{\lambda(a)}\psi(-a).
\]
We call $\chi$ even if $\lambda=1$, and odd otherwise.

\begin{proposition}[Degree sums and the dual polynomial]\label{ffidentity}
For $m\ge0$ set $k=n-1-m$. The fixed-degree Poisson formula is
\begin{equation}\label{fffourier}
 q^{n-m}A_m=
 \begin{cases}
 G_f(0,\chi)+(q-1)\displaystyle\sum_{0\le j<k}B_j-B_k,
                                &\lambda=1,\\
 \gamma_\lambda B_k,            &\lambda\ne1 .
 \end{cases}
\end{equation}
Equivalently, with $z=(qu)^{-1}$, its generating function is
\begin{equation}\label{fffunctional}
 \begin{aligned}
 (1-qu)\cL(u,\chi)&=(u-1)u^{n-1}\mathcal K_f(z,\chi)
                                      &&(\lambda=1),\\
 \cL(u,\chi)&=q^{-1}\gamma_\lambda u^{n-1}\mathcal K_f(z,\chi)
                                      &&(\lambda\ne1).
 \end{aligned}
\end{equation}
For the principal character one interprets $\cL(u,\chi)=\sum_{m\ge0}A_m u^m$ as a rational function.
\end{proposition}

\begin{proof}
Finite Fourier inversion gives
\[
 \chi(g)=q^{-n}\sum_{V\bmod f} G_f(V,\chi)e(-gV/f).
\]
Take representatives of degree less than $n$. For $0\le m<n$, write $g=T^m+h$ with $\deg h<m$. Summing over $h$ kills the frequency $V$ unless $\deg V\le k$, with the zero polynomial included. In fact the $m$ coefficients of $h$ test the first $m$ negative Laurent coefficients of $V/f$. Explicitly, the identity before grouping the frequencies is
\[
 A_m=q^{m-n}\sum_{\deg V\le k}
           G_f(V,\chi)\,e(-T^mV/f).
\]
Here $V$ runs over all polynomials in the indicated range. For $\deg V<k$ the surviving phase is $1$, and for $\deg V=k$ it is $\psi(-\operatorname{lc}V)$. Since $G_f(aV,\chi)=\overline{\lambda(a)}G_f(V,\chi)$ for $a\in\F_q^\times$, the inner degrees have multiplier $\sum_a\overline{\lambda(a)}$ over the nonzero constants and the boundary degree has multiplier $\gamma_\lambda$. In the even case $\gamma_\lambda=-1$. In the odd case $G_f(0,\chi)=0$. For $m\ge n$ complete residue classes give $A_m=q^{m-n}G_f(0,\chi)$. This proves \eqref{fffourier}.

For odd $\chi$ reverse the coefficients in \eqref{fffourier}. For even $\chi$, subtract the formula at $m-1$ from the one at $m$ to obtain
\begin{equation}\label{ffdiff}
 A_m-qA_{m-1}=q^{m-n}(B_{n-m}-q B_{n-1-m}).
\end{equation}
This holds also at $m=0$ because $G_f(0,\chi)+(q-1)\sum_{j=0}^{n-1}B_j=0$ by Fourier inversion at zero. Multiplying by $u^m$ and summing proves the first line of \eqref{fffunctional}. Conversely, coefficient extraction recovers \eqref{ffdiff}, and summation with $A_{-1}=0$ restores \eqref{fffourier}, including its zero frequency.
\end{proof}

For $q$ prime, $q\equiv1\bmod4$, and $\psi(a)=\exp(2\pi i a/q)$, the quadratic symbol $\chi_f$ has trivial $\lambda$ for $n$ even and quadratic $\lambda$ for $n$ odd. In the latter case $\gamma_\lambda=\sqrt q$. Thus \eqref{fffourier} gives exactly the two cases of \cite[Proposition 3.1]{Flo}. Equations (3.3)--(3.4) in its proof give the Fourier argument for general characters. The evaluation of individual Gauss sums at prime powers is a separate step in \cite[Lemma 3.2]{Flo}. For the cubic specialization see \cite[Proposition 2.13]{DFL}.

Primitivity enters when one identifies the dual polynomial. For primitive $\chi$ one has $G_f(V,\chi)=\overline{\chi(V)}G_f(1,\chi)$ for every $V$, so
\[
 \mathcal K_f(z,\chi)=G_f(1,\chi)\cL(z,\bar\chi).
\]
This gives the usual functional equation, with the factor $1-u$ removed on completion in the even case. For imprimitive $\chi$, nonunit frequencies can survive. Indeed, if $\chi$ is induced from a proper divisor $f_0$ of $f$ with $\rad(f)=\rad(f_0)$, summing first over the lifts of a class modulo $f_0$ forces $f/f_0\mid V$ by additive orthogonality. In particular $G_f(1,\chi)=0$, although the entire transform cannot vanish by Fourier inversion.

Thus Fourier inversion on residue classes gives Poisson summation on each affine set of monic polynomials of fixed degree. Summing these identities over the degree gives the functional equation, and extracting coefficients reverses that last step. This precise correspondence permits one to choose the form best suited to the average.

\subsection{The functional equation with Gauss sums}\label{cechfe}

The functional equation used by \cech\ in the ratios problem \cite[Proposition 2.3 and Appendix A]{C1} and in the shifted moments \cite[Proposition 2.1]{C2} addresses the same difficulty as \eqref{fffourier}. After interchange, indices with repeated prime factors occur even when the original discriminant is fundamental. One could pass to an inducing primitive character and restore the missing Euler factors separately. \cech's formulation keeps the given modulus in the functional equation and makes its full Fourier transform available for the next summation.

Let $\chi$ be any Dirichlet character modulo $N$, with $\chi(-1)=(-1)^a$, $a\in\{0,1\}$. In the normalization of \cite{C2}, put
\[
 \tau_N(\chi,\ell)=\sum_{b\bmod N}\chi(b)e^{2\pi i b\ell/N},
 \qquad
 K_N(s,\chi)=\frac1{\sqrt N}\sum_{\ell\ge1}
                     \frac{\tau_N(\chi,\ell)}{\ell^s}.
\]
Then, by meromorphic continuation,
\begin{equation}\label{cechgeneral}
 L(s,\chi)=i^{-a}N^{1/2-s}\pi^{s-1/2}
 \frac{\Gamma((1-s+a)/2)}{\Gamma((s+a)/2)}
 K_N(1-s,\chi).
\end{equation}
For primitive $\chi$ the identity $\tau_N(\chi,\ell)=\bar\chi(\ell)\tau_N(\chi,1)$ reduces $K_N$ to a constant times $L(s,\bar\chi)$. For imprimitive $\chi$ this substitution can fail at $(\ell,N)>1$. Equivalently, if $\chi^*$ has conductor $c\mid N$ and induces $\chi$, then
\[
 L(s,\chi)=L(s,\chi^*)\prod_{\substack{p\mid N\\p\nmid c}}
                   (1-\chi^*(p)p^{-s}).
\]
Applying the usual functional equation at conductor $c$ leaves a quotient of finite Euler products when the result is expressed in terms of $L(1-s,\bar\chi)$. Formula \eqref{cechgeneral} carries this information in the dual coefficients. For the multiple Dirichlet series this matters because $N$ varies in the outer sum.

\subsection{Poisson summation and Mellin inversion over the rationals}\label{mellinQ}

The two directions of the argument are useful in different applications. Poisson summation displays the dual frequencies. The functional equation allows the same transformation inside a multiple Dirichlet series. We spell out the equivalence for a fixed character, including the terms at zero. The forward argument is the one used in \cite[Appendix A]{C1}.

Let $F$ be a Schwartz function on $\mathbb R$ with $F(-x)=(-1)^a F(x)$. Only this parity component contributes to the two-sided character sum. Use the transforms
\[
 \mathcal F F(y)=\int_{\mathbb R}F(x)e^{-2\pi ixy}\,dx,\qquad
 \widetilde F(s)=\int_0^\infty F(x)x^s\,\frac{dx}{x}.
\]
Write $F^\vee=\mathcal F F$ and set
\begin{align*}
 S(t)&=\sum_{m\ge1}\chi(m)F(mt/\sqrt N),
 &c&=\tfrac12\chi(0)F(0),\\
 D(t)&=\frac1{\sqrt N}\sum_{\ell\ge1}\tau_N(\chi,\ell)
                        F^\vee(\ell t/\sqrt N),
 &d&=\frac{\tau_N(\chi,0)}{2\sqrt N}F^\vee(0).
\end{align*}
Here $\chi(0)=0$ for $N>1$, and the character modulo one is identically one. The factor $1/2$ occurs because both sums use positive indices.

\begin{proposition}[Mellin form of character Poisson summation]\label{mellinprop}
For all such $F$ and $t>0$, the character Poisson formula is
\begin{equation}\label{poissonQ}
          S(t)+c=t^{-1}\{D(t^{-1})+d\}.
\end{equation}
Its Mellin transform gives \eqref{cechgeneral}. Conversely, \eqref{cechgeneral} with the usual meromorphic continuation, polar data and polynomial bounds in vertical strips for $L(s,\chi)$ implies \eqref{poissonQ}.
\end{proposition}

\begin{proof}
Summing over the progressions $b+N\Z$ with weight $\chi(b)$ gives the Fourier coefficient $\tau_N(\chi,\ell)$ at frequency $\ell$. Pairing opposite indices on both sides and dividing by two gives \eqref{poissonQ}.

\smallskip
\noindent\emph{From Poisson summation to the functional equation.}
For $\Re s>1$ the Mellin transform of $S$ is
\[
 Z_F(s)=N^{s/2}\widetilde F(s)L(s,\chi).
\]
Splitting the integral at $1$ and applying \eqref{poissonQ} on $(0,1)$ gives
\begin{equation}\label{mellinsplit}
 Z_F(s)=
 \int_1^\infty\left(S(t)t^s+D(t)t^{1-s}\right)\frac{dt}{t}
                  +\frac{d}{s-1}-\frac{c}{s}.
\end{equation}
The integral is entire by rapid decay. For $\Re s<0$ the right side is also the Mellin transform of $D$ at $1-s$, as is seen by splitting the latter at $1$ and using \eqref{poissonQ} in reverse. Thus
\begin{equation}\label{mellindual}
 Z_F(s)=N^{(1-s)/2}\widetilde{F^\vee}(1-s)K_N(1-s,\chi).
\end{equation}
The archimedean identity is
\begin{equation}\label{archid}
 \widetilde{F^\vee}(1-s)=i^{-a}\pi^{s-1/2}
 \frac{\Gamma((1-s+a)/2)}{\Gamma((s+a)/2)}\widetilde F(s).
\end{equation}
Indeed the cosine and sine kernels on the positive half-line give the multipliers
$2(2\pi)^{s-1}\Gamma(1-s)\sin(\pi s/2)$ and
$-2i(2\pi)^{s-1}\Gamma(1-s)\cos(\pi s/2)$, respectively. These Mellin integrals may first be taken with exponential damping in $0<\Re s<1$. The reflection and duplication formulas for $\Gamma$ give \eqref{archid}. Substituting in \eqref{mellindual} and cancelling a nonzero Mellin transform meromorphically proves \eqref{cechgeneral}.

\smallskip
\noindent\emph{From the functional equation to Poisson summation.}
Now start from \eqref{cechgeneral} and \eqref{archid}, so that \eqref{mellindual} holds. For $b>1$ and $0<\eta<1$, Mellin inversion and a shift to $\Re s=-\eta$ give
\[
 S(t)=\frac{1}{2\pi i}\int_{(b)}Z_F(s)t^{-s}\,ds
     =\frac{d}{t}-c+
       \frac{1}{2\pi i}\int_{(-\eta)}Z_F(s)t^{-s}\,ds.
\]
Here $(b)$ denotes the upward vertical line. The continued Mellin transform decays rapidly in this strip away from its poles, by integration by parts. At $s=1$ the residue of $L(s,\chi)$ is $\tau_N(\chi,0)/N$, giving $d$ in $Z_F$. At zero $\widetilde F$ has residue $F(0)$. For even $\chi$ the value $L(0,\chi)$ is $-\chi(0)/2$, and for odd $\chi$ we have $F(0)=0$. The residue at zero is therefore $-c$. These facts also follow from the finite Hurwitz zeta expansion of $L(s,\chi)$. In the last integral substitute \eqref{mellindual} and change variables to $w=1-s$. The new line is $\Re w=1+\eta$, on which the dual series converges absolutely. Mellin inversion gives $t^{-1}D(t^{-1})$, proving \eqref{poissonQ}.
\end{proof}

For a nonprincipal character both constants vanish. For a principal character with $N>1$ the zero frequency on the dual side contributes $d/t$. Dropping it would lose the pole at $s=1$. The function-field counterpart is $G_f(0,\chi)$ in \eqref{fffourier}. There the substitution $u=q^{-s}$ turns $u\mapsto(qu)^{-1}$ into $s\mapsto1-s$. Extracting a coefficient of the resulting series plays the role of Mellin inversion.

\subsection{The corresponding statement over a number field}\label{adelic}
Tate's zeta integral \cite{Tate} gives the same correspondence over a number field $K$. It also specifies what can be recovered from the functional equation of one character. Let $\phi$ be a Schwartz--Bruhat function on the adeles $\mathbb A_K$, and take the self-dual Fourier transform $\phi^\vee$ for the standard character trivial on $K$. Write $C_K=\mathbb A_K^\times/K^\times$ for the idele class group. Put
\[
 \Theta_\phi(x)=\sum_{\alpha\in K^\times}\phi(\alpha x).
\]
With the self-dual measure, Poisson summation over $K$ reads
\begin{equation}\label{poissonK}
 \Theta_\phi(x)+\phi(0)=|x|^{-1}
           \big(\Theta_{\phi^\vee}(x^{-1})+\phi^\vee(0)\big).
\end{equation}
Choose a multiplicative section $t\mapsto x_t$ of the norm onto $\mathbb R_{>0}$ and give the compact norm-one subgroup $C_K^1$ probability Haar measure. For a character $\omega$ of $C_K^1$, extended trivially along this section, put
\[
 T_{\phi,\omega}(t)=\int_{C_K^1}\Theta_\phi(yx_t)\omega(y)\,dy .
\]
Integrating \eqref{poissonK} against $\omega$ gives
\[
 T_{\phi,\omega}(t)+\one_{\omega=1}\phi(0)
 =t^{-1}\big(T_{\phi^\vee,\bar\omega}(t^{-1})
                    +\one_{\omega=1}\phi^\vee(0)\big).
\]
This is exactly the form of \eqref{poissonQ}. Unfolding the Mellin integral of $T_{\phi,\omega}$ for $\Re s>1$ gives the global zeta integral $Z(\phi,\omega,s)$ with compatible multiplicative measures. Splitting at one as in \eqref{mellinsplit} gives
\[
 Z(\phi,\omega,s)=Z(\phi^\vee,\bar\omega,1-s).
\]
For factorizable $\phi$ the local integrals give the Hecke $L$-factors at unramified places with standard data. The remaining local integrals record the chosen test functions and the archimedean factors. In the converse direction Mellin inversion with the polar terms and the usual vertical decay recovers the identity for the chosen $\omega$. Recovering \eqref{poissonK} for arbitrary $\phi$ uses these identities for all $\omega$ and uniqueness of Fourier coefficients on $C_K^1$.

\subsection{From the individual functional equation to the moment series}

We now return to the average. The variable $s$ will henceforth usually measure the height of the character, and $w$ will denote the argument of its $L$-function. The same transformation that gave \eqref{fffunctional} or \eqref{cechgeneral} can be applied after two absolutely convergent sums are interchanged. Which terms are visible in the final moment depends on the poles in the height variable.

For a smooth compactly supported function $\Phi$ on $(0,\infty)$ write
$\wh\Phi(s)=\int_0^\infty\Phi(x)x^{s-1}\,dx$. If $H(\chi)$ is the chosen height and $t_\chi$ a fixed arithmetic weight, the series
\[
 A(s,w)=\sum_\chi t_\chi H(\chi)^{-s}L(w,\chi)
\]
gives the smoothed first moment by integrating $A(s,w)\wh\Phi(s)X^s$ on a vertical line in its initial domain, with measure $ds/(2\pi i)$. For a pole of order at most two at $s=\beta$ on the slice $w=1/2$, let $a,b$ denote the coefficients of $(s-\beta)^{-2}$ and $(s-\beta)^{-1}$. Its contribution after shifting the contour is
\begin{equation}\label{resrule}
 X^\beta\mathcal P_\beta(a,b;\Phi),\qquad
 \mathcal P_\beta(a,b;\Phi)=a\{\wh\Phi(\beta)\log X+\wh\Phi'(\beta)\}
                          +b\wh\Phi(\beta).
\end{equation}
A nonnegative, nonzero $\Phi$ makes $\wh\Phi(\beta)>0$ for real $\beta$. Establishing $a\ne0$ is a separate arithmetic question.

For a fixed-degree sum one uses Cauchy's formula. Let $u$ record the degree in question, which can be half the conductor degree. The principal parts on one circle give
\begin{equation}\label{circle}
 [u^j]\sum_{\zeta^b=1}
 \left(\frac{A_\zeta}{(1-u/(R\zeta))^2}+
       \frac{B_\zeta}{1-u/(R\zeta)}\right)
 = R^{-j}\sum_{\zeta^b=1}((j+1)A_\zeta+B_\zeta)\zeta^{-j}.
\end{equation}
The degree of the polynomial in $j$ records the pole order. Its coefficients also remember the arguments of the poles. Fourier inversion detects whether the periodic coefficient vanishes identically. Determining its sign in one residue class requires evaluating a particular Fourier sum.

\subsection{Two constructions of a multiple Dirichlet series}
One construction introduces correction factors at prime powers to obtain a system of functional equations \cite{DGH,FHL}. A sieve then restores the squarefree condition. For a fixed sieve divisor the functional equations can give a large continuation region. Summing over the divisor may reduce it substantially. The work of Diaconu and Whitehead \cite{DW} on the quadratic third moment illustrates the effect of this step on a secondary residue.

A second construction starts with the desired coefficients \cite{C0,C1,C2,GZD}. One exchanges the sums in a region of absolute convergence, applies reciprocity, and uses functional equations that allow imprimitive characters. The resulting Gauss sums carry the local information lost by suppressing imprimitive terms. If the representations agree on overlaps, one removes the known polar factors and applies Bochner's tube theorem \cite{Boch} to the connected union of tubes. The convex hull is taken in the real parts of the complex variables. In the function-field application, periodicity then permits descent to $u=q^{-2s}$ and $v=q^{-w}$. Bounds on the new contour and summability in any remaining arithmetic parameters require further estimates.

We use RH for the Riemann hypothesis for $\zeta$, GRH for the generalized Riemann hypothesis in the indicated families, and GLH for the corresponding generalized Lindel\"of hypothesis. Throughout, $\eps$ is arbitrarily small and positive. Constants may depend on fixed weights, fields and $\eps$.

\subsection{How far does the moment series have to continue?}\label{range}
Suppose $A(s,\half)$ is represented by an absolutely convergent Dirichlet series on $\Re s=b$. To isolate a secondary term at $\beta<b$, it suffices to continue it meromorphically to a neighbourhood of the strip $\theta\le\Re s\le b$ for some $\theta<\beta$. Assume finitely many poles there, none on the boundary, and polynomial vertical growth away from them. Mellin inversion gives
\begin{equation}\label{strip}
 M_1(X;\Phi)=
 \sum_{\theta<\Re\rho<b}\mathop{\rm Res}_{s=\rho}
   \big(A(s,\half)\wh\Phi(s)X^s\big)+O_\Phi(X^\theta).
\end{equation}
Indeed the rapid decay of $\wh\Phi$ absorbs the vertical growth, both on the new line and on the horizontal segments. With shifts, one needs the corresponding estimates locally uniformly in the shifts, after combining colliding poles. The coefficient analogue only requires continuation out to a suitable circle in \eqref{circle}.

In the direct multiple Dirichlet series method used by Hong and Fang \cite{HF} and developed in \cite{HC,H46,HQ}, the calculation starts with the coefficients of the desired moment. One seeks enough overlapping domains to place the new contour inside their envelope of holomorphy after removing polar factors. This simplifies the calculation in two respects. One needs only the transformations that enlarge the domain in the required direction, and one can retain the original local restrictions throughout the continuation. A global meromorphic continuation of the moment series in all its variables is unnecessary. The approach can still use the global functional equation of an individual $L$-function or Kubota series.

The two stages of the quartic first moment illustrate the role of the continuation boundary. The first continuation in \cite{H46} reaches lines just to the right of $49/58$ on the central slice. This suffices for the pole at $1$ but leaves $3/4$ outside the contour shift. The additional representation in \cite{HQ} reaches $7/10+\eps$. Choosing $\eps<1/20$ puts the double pole at $3/4$ strictly between the contours. Formula \eqref{strip} then recovers both Laurent coefficients in \eqref{q4}. Extending the series farther to the left plays no role in this calculation.

Diaconu, Ion, Pa\c{s}ol and Popa (DIPP) \cite[Sections 4--6 and 10]{DIPP} use global meromorphic continuation at the level of their \emph{perfect} auxiliary multiple Dirichlet series. In their construction the functional equations relate several components, and the correction factors at prime powers are chosen to make these equations compatible. The argument uses the global analytic theory of these building blocks before recovering the prescribed coefficients by sieving. This entails additional calculations with local rational functions, ray class projections and bounds uniform in the sieve divisors. In return the same system handles several twists and parameter restrictions. Even when each auxiliary function continues throughout its complex variables, a sum over sieve divisors requires a separate convergence argument. Thus the global continuation in this method concerns the auxiliary functions. The final moment formula only uses a region where the sieved series and its bounds are justified.

\section{First moments over function fields}\label{ffone}

We begin with the contribution of squares in a quadratic family. Cubic characters will then illustrate how the number of parameters and the residue of a Gauss sum series affect different terms. The quartic and sextic cases distinguish a double pole that has been evaluated from a prospective pole still inside the error term. Throughout this section $q$ is fixed and the degree tends to infinity.

\subsection{The quadratic family and the dual squares}
Hoffstein and Rosen \cite{HR} studied function-field averages of quadratic $L$-series. For the hyperelliptic ensemble, Andrade and Keating \cite{AK} evaluated the leading average over $\cH_{2g+1}$. Florea \cite[Theorem 1.1]{Flo} obtained, for a fixed prime $q\equiv1\pmod4$ and $X=q^{2g+1}$,
\begin{equation}\label{flo}
 \sum_{D\in\cH_{2g+1}}L_q(\half,\chi_D)
  =X P_1(\log X)+X^{1/3}R_1(\log X)+O(X^{1/4+\eps}),
\end{equation}
where both polynomials have degree one. We use subscripts on $P$ and $R$ to indicate degrees, with coefficients allowed to vary from one formula to the next.

The direct square terms explain one of the logarithms. The two pieces of the exact functional equation have lengths $g$ and $g-1$ in degree. On writing $f=l^2$, the weight at the centre is $|l|^{-1}$. Before imposing coprimality, each degree of $l$ therefore contributes exactly one. The density for $(l,D)=1$ changes the constant. The other logarithm is more subtle. After applying \eqref{fffourier} in the discriminant variable, square frequencies in the transform of the nonsquares give a second contour integral. Combining this integral with the direct square contribution cancels some of the boundary terms. A residue of order $gq^{2g/3}$ remains. Bounding the original nonsquares as one error term would conceal the residue.

The even-degree ensemble illustrates a further effect. In the notation of \cite{Jung}, the lower term in degree $2g+2$ has the form $q^{2g/3+2}(a_g g+b_g)$, where the coefficients depend on $g\bmod 3$. The trivial zero at $v=1$ for an even character changes the completed polynomial. Formula \eqref{circle} explains how a linear factor and residue-class dependence can occur together.

\subsection{Two cubic averages}
For $q\equiv2\pmod3$, \dfl\ \cite{DFL} proved
\begin{equation}\label{dflmain}
 \sum_{\chi\in\cC_3(g)}L_q(\half,\chi)
   =C_q q^{g+2}+O(q^{(7/8+\eps)g}).
\end{equation}
The same paper treated a Kummer family with $q\equiv1\pmod3$ and a prescribed nontrivial restriction to $\F_q^\times$. Its main term has the form $(C_1g+C_2)q^{g+1}$, with error $O(q^{((1+\sqrt7)/4+\eps)g})$. The two sums have different leading orders even though the corresponding means are of constant order.

The count helps explain the discrepancy. In the Kummer case a finite prime may be given either of two nontrivial local cubic characters. Before imposing a restriction at infinity the counting series is
\[
       \prod_P(1+2u^{\deg P})
       =(1-qu)^{-2}\prod_P(1+2u^{\deg P})(1-u^{\deg P})^2 .
\]
The second product is regular and nonzero at $u=1/q$. The analogous non-Kummer count in \eqref{cq} has a simple pole. A different Kummer average, obtained from a single cubic residue symbol for each squarefree modulus, occurs in David and Meisner \cite{DM}. They show that the mean in their family changes from bounded size above $w=1/3$ to linear growth in the degree at $w=1/3$. Prescribing the character at infinity and prescribing a choice of symbol at every prime impose different restrictions.

\subsection{Separating a residue of order \texorpdfstring{$q^{5g/6}$}{q to the power 5g/6}}
The computations in \cite[Remarks 4.5 and 5.6]{DFL} already exhibit lower-order contributions. In \eqref{dflmain} the gap $7/8-5/6=1/24$ prevents their detection in the final formula. Hong and Fang \cite{HF} recovered the non-Kummer estimate by taking a coefficient of a double Dirichlet series. The subsequent work \cite{HC} keeps the first difference produced by the functional equation, in schematic block notation $B_{j,k}-qB_{j-1,k}$. The blocks group the dual frequency and the sieve divisor by degree. Summing over the latter before estimating the former produces local factors that retain the sign of the M\"obius function.

After interpolation and continuation, the coefficient contour crosses three poles at $u=q^{-5/3}\zeta$, $\zeta^3=1$. The residue sum is normally convergent in a neighbourhood of the relevant parameters. This justifies undoing the first difference in the computation of the residue. The resulting formula of \cite[Theorem 1.1]{HC} is
\begin{equation}\label{ffcube}
 \sum_{\chi\in\cC_3(g)}L_q(\half,\chi)
 = C_q q^{g+2}+\mathcal B_q(g)q^{5g/6}
       + O(q^{(23/28+\eps)g}).
\end{equation}
Here, with $\xi=e^{2\pi i/3}$ and constants as in that paper,
\[
 \mathcal B_q(g)=q^{5/3}\sum_{j=0}^2 c_j\xi^{-j(g/2+1)},\qquad
 c_0<0,\quad c_2=\overline{c_1}.
\]
Consequently the mean of $\mathcal B_q(g)$ over the three even classes modulo six is negative. This proves nonvanishing in at least one class. The improved gap $5/6-23/28=1/84$ is small but positive.

There is also a useful quantitative distinction between the untwisted and twisted conclusions. The error in the twisted formula of \cite[Theorem 1.2]{HC} is
\[
 O\left(q^{(23/28+\eps)(g+2)}|h|^{5/14+\eps}\right).
\]
Thus a twist of degree less than $(1/30-\delta)(g+2)$ keeps this absolute bound below $q^{5(g+2)/6}$, for fixed $\delta>0$ and sufficiently small $\eps$. A relative estimate for the twisted secondary term would also require a lower bound on its coefficient.

\subsection{Quartic and sextic families}
The quartic family illustrates why a calculation of pole order is indispensable. For $q\equiv3\pmod4$, the first estimate in \cite{HF4} had error $O(q^{(3/5+\eps)g})$. The second analysis \cite[Theorem 1.1]{HFS} gives, with $j\equiv g/3+1\pmod4$,
\begin{equation}\label{ffquart}
 \sum_{\chi\in\cC_4(g)}L_q(\half,\chi)
 =C_q' q^{2g/3}+(\alpha_jg+\beta_j)q^{g/2}
           +O(q^{(16/33+\eps)g}),\qquad \alpha_j<0 .
\end{equation}
The relevant Gauss sum series has a functional equation over the constant extension. The analytic theory goes back to Hoffstein \cite{Hoff} and Patterson \cite{Patff}. In \cite{HFS} selected factors of the sieve divisor are summed together with the Gauss sum modulus, preserving their character values. Two orders of summation give complementary estimates. Four double poles contribute, and the sign of each $\alpha_j$ requires the arithmetic calculation of all four leading coefficients.

In the scale $X=q^{2g/3}$ the new error exponent is $8/11$, which lies $1/44$ below $3/4$. The coefficient of $X^{3/4}\log X$ is $3\alpha_j/(2\log q)$. Keeping track of this conversion is essential when comparing \eqref{ffquart} with the quartic moment over $\Q$.

For $q\equiv-1\pmod6$, the trivial twist in the sextic first moment of \cite{HNV} gives
\begin{equation}\label{ffsextic}
 \sum_{\chi\in\cC_6(g)}L_q(\half,\chi)
       =C_{6,q}X+O(X^{13/14+\eps}),\qquad X=q^{2g/5}.
\end{equation}
A potential pole at $s+w=7/6$ projects to $s=2/3$ at the centre. Formula \eqref{ffsextic} does not determine whether a term of this size survives. Its uniform twisted counterpart is already strong enough for a different application in Section~\ref{lb}.

\section{Absolute second moments over function fields}\label{fftwo}

The first-moment diagonal consists of perfect powers. For the absolute second moment the exponents of two indices must agree modulo the character order at each prime. We first derive this local condition and then compare the results available in the three higher orders.

\subsection{Taking the trivial twist}
For monic $h_1,h_2$ define
\begin{equation}\label{twodef}
 M_{2,r}(h_1,h_2;g)=\sum_{\chi\in\cC_r(g)}
       \chi(h_1)\overline{\chi(h_2)}\,|L_q(\half,\chi)|^2 .
\end{equation}
The untwisted moment is $M_{2,r}(1,1;g)$. Taking $h_1=h_2=h$ instead inserts the indicator of $(h,\cond\chi)=1$. More generally a positive multiple of $r$ in the exponent of a prime leaves a coprimality condition. This accounts for the distinction between the radical of a twist and that of its power-free part.

For the quadratic family the two central factors coincide. With $q\equiv1\pmod4$ fixed, the specialization $\ell=1$ of Bui and Florea \cite[Theorem 2.5]{BF} gives
\begin{equation}\label{quad2}
 \frac{1}{\#\cH_{2g+1}}\sum_{D\in\cH_{2g+1}} |L_q(\half,\chi_D)|^2
 =P_3(g)+O(q^{-g+\eps g}).
\end{equation}
The leading term is $\eta_2(1;1)g^3/3$ in their notation. Since $\#\cH_{2g+1}=(1-q^{-1})q^{2g+1}$, the error in the sum is $O(X^{1/2+\eps})$. In particular the exponent $1/4$ from \eqref{flo} belongs to a different moment.

One can see the change of logarithmic degree before evaluating any contour integral. At an unramified prime the quadratic condition on the two exponents is $b+c\equiv0\bmod2$, while for an absolute square with character order $r$ it is $b-c\equiv0\bmod r$. With a common variable $x$ the corresponding local sums are
\begin{equation}\label{diagseries}
 \sum_{\substack{b,c\ge0\\ b\equiv c\bmod r}}x^{b+c}
       =\frac{1+x^2+\cdots+x^{2r-2}}{(1-x^r)^2}
       =\begin{cases}
        1+3x^2+O(x^4),&r=2,\\
        1+x^2+O(x^3),&r\ge3 .
       \end{cases}
\end{equation}
The coefficients $3$ and $1$ count the pairs of total degree two. At $x=|P|^{-1/2}$ the product therefore contains respectively three zeta factors and one. An additional summation over degrees takes the corresponding pole orders to polynomial degrees three and one. Justifying the full prediction still requires control of the complementary terms.

\subsection{The role of the root number}
The central functional equation gives $L_\chi^2=\epsilon(\chi)|L_\chi|^2$ for the Dirichlet families under consideration. In particular $|T_2|\le M_2$. In the expansion of $T_2$, the diagonal for a character of order $r$ has local sum
\begin{equation}\label{algdiag}
       \sum_{\substack{b,c\ge0\\ b+c\equiv0\bmod r}} x^{b+c}
            =\sum_{k\ge0}(rk+1)x^{rk}
            =\frac{1+(r-1)x^r}{(1-x^r)^2}.
\end{equation}
For $r>2$ the product over primes converges at $x=|P|^{-1/2}$, or at $x=p^{-1/2}$ over $\Q$. The difference from \eqref{diagseries} is already visible at $x^2$. A separate issue is the average of the root numbers in the dual sum. Thus a prediction for $T_2$ requires more than the unitary prediction for $M_2$.

\subsection{The cubic diagonal and the size of the remainder}\label{cubdiag}
Here $q\equiv2\pmod3$ and $g$ is even. The published bound of \dfl\ \cite[Proposition 6.1]{DFLn} is
\begin{equation}\label{dflupper}
 M_{2,3}(1,1;g)\ll_{q,\eps} q^{g+2}g^{1+\eps}.
\end{equation}
For clarity we describe separately the more precise formula reported in the unpublished manuscript \cite{MF}. This also gives an example in which evaluating the diagonal and bounding the full moment to the same precision are distinct problems.

Write $h=(h_1,h_2)$, $H=h_1h_2^2$, $j_P=\ord_P(H)\bmod3$ and $x_P=|P|^{-1/2}$. Define
\[
 D_j(x,y)=\sum_{\substack{b,c\ge0\\j+b+2c\equiv0\bmod3}}x^by^c .
\]
The identity
\[
 (1-x^3)(1-y^3)
 \begin{pmatrix}D_0\\D_1\\D_2\end{pmatrix}
 =\begin{pmatrix}1+xy+x^2y^2\\ x^2+y+xy^2\\ x+x^2y+y^2\end{pmatrix}
\]
follows by sorting each exponent modulo three. The diagonal coefficient is
\begin{equation}\label{dh}
 d_h=c_q\prod_P(1-x_P^2)
     \left\{\kappa_P D_{j_P}(x_P,x_P)
                  +(1-\kappa_P)\one_{P\nmid H}\right\}.
\end{equation}
For $P\nmid H$ the entire local factor is $1+O(|P|^{-3/2})$ by \eqref{diagseries}. The remaining factors are positive. For an odd-degree prime one obtains the simple check
\[
       \frac{d_{(P,1)}}{d_{(1,1)}}=
       \frac{x_P+x_P^2+x_P^3}{1+x_P^2+x_P^4}
       =\frac{x_P}{1-x_P+x_P^2}.
\]

For fixed $h$, the assertion of \cite[Theorem 1.1]{MF} is
\begin{equation}\label{MFfixed}
             M_{2,3}(h_1,h_2;g)
       =q^{g+2}\{g d_h+O_{q,h}(\sqrt g)\}.
\end{equation}
In particular the untwisted mean in that assertion is
\begin{equation}\label{MFunit}
       \frac{M_{2,3}(1,1;g)}{\#\cC_3(g)}
          =\frac{d_{(1,1)}}{c_q}g+O_q(\sqrt g).
\end{equation}
The power saving in the count following \eqref{cq} justifies division at this precision. The relative error need not be uniform over twists. If $h_1=h_2$ is the product of all even-degree primes of degree at most $g+2$, the left side of \eqref{MFfixed} vanishes identically, even though each factor in \eqref{dh} is positive.

Goel and Ray \cite{GR} consider a square without conjugation in the function-field cubic family. In that family \eqref{dflupper} implies $|T_2|\ll_{q,\eps}q^{g+2}g^{1+\eps}$. A term of order $q^{g+2}g^2$ with a nonzero constant, as suggested by the displayed formula in \cite[Theorem A]{GR}, would be incompatible with this bound under the same normalization. Table~\ref{tabtwo} uses only the absolute moment estimate.

\subsection{Reflection and the central coefficient}
We record the mechanism in \cite{MF} which is responsible for the square root of $g$ in \eqref{MFfixed}. On expanding the two completed polynomials, let $k=\deg N_1+\deg N_2\le g$ denote the total degree after reflection. For a noncube $M=HN_1N_2^2$ remove cube factors to form $M_0$, put $R=\rad M_0$, and set $\lambda=\one_{3\mid\deg M_0}$. The polynomial part of the generating series in the conductor parameter satisfies
\[
 Q_M(u)=\frac{1-qu}{(1-u)^\lambda}L_{q^2}(u,\chi^{(M_0)}),
 \qquad Q_M(u)=-q^d u^d Q_M(1/(q^2u)),\quad d=\deg R-\lambda ,
\]
where the first $L$-function is in polynomial notation. The remaining Euler product encodes the sieve.

Write $s=g-k$, $w=k+\deg\rad H-\deg R$, and let $\ell$ be the index from the remaining Euler product. Here $s,w$ are nonnegative integers. Up to negligible terms the two estimates for a normalized block in the central range have common factor $O_{q,h}(\sqrt{g+3})$. The key identity for their minimum is
\begin{equation}\label{minimum}
 \min\{q^{-\ell+w/4},q^{-s+\ell-3w/4}\}
      =q^{-s/2-w/4-|\ell-(s+w)/2|}.
\end{equation}
The sum over $\ell$ is bounded after extracting $q^{-s/2-w/4}$, and the sums over $s$ and $w$ converge. This comparison uses two estimates for the \emph{same} block. Separating a principal character contribution on only one side of the functional equation would invalidate the comparison.

A central difference has a finer error for a concrete reason. Put $a=q^{-1/2}$, $z=e^{x/g}$ and
\[
 C_g(x)=\frac{e^{-x}(1-a)^2}{q^{g+2}(1-az)^2}
 \sum_{\chi\in\cC_3(g)}\chi(H)\cL(az,\chi)\cL(az,\bar\chi).
\]
The functional equation makes $C_g$ even. The difference $C_g(x)-C_g(0)$ kills the middle coefficient and weights a pair at distance $s$ by $2(\cosh(sx/g)-1)$. For bounded $x$ the extra factor is $O(|x|^2s^2/g^2)$. Its product with \eqref{minimum} is still summable, improving the normalized error to $O_{q,h}(|x|^2g^{-3/2})$ in the difference formula of \cite[Theorem 1.3]{MF}. The cancellation of the middle coefficient also explains why this formula leaves the constant term at $x=0$ undetermined.

\subsection{A lower bound from the twisted first moment}\label{lb}
The first moment alone gives a lower bound of order $X$ for $M_2$ by Cauchy's inequality. A short polynomial recovers the missing logarithm. This is an instance of the lower-bound method of Rudnick and Soundararajan \cite{RS}. We include the details because the same calculation works for two orders and uses only a small part of the uniformity in the first moment.

\begin{proposition}\label{lower}
For $r=4$ or $6$, fix $q\equiv-1\pmod r$ as in \eqref{height}. The twisted first-moment estimates of \cite[Theorems 3.4 and 5.3]{HNV} imply
\[
               M_{2,r}(1,1;g)\gg_q X\log X
\]
as $g$ tends to infinity through the admissible genera.
\end{proposition}

\begin{proof}
Let $d=1+g/(r-1)$, so that $Y=q^{2d}$, and put $D=\lfloor d/100\rfloor$. Let $\mathcal A$ consist of the squarefree monic polynomials of degree at most $D$. Set
\[
             B(\chi)=\sum_{n\in\mathcal A}|n|^{-1/2}\chi(n).
\]
We first prove
\begin{equation}\label{shortupper}
          \sum_{\chi\in\cC_r(g)}|B(\chi)|^2\le Y(D+1).
\end{equation}
Use the parametrization in Section~\ref{families} and enlarge the outer sum to all monic $F\in\F_{q^2}[T]$ of degree $d$. For these new parameters use the residue symbol $(n/F)_r$ with its usual multiplicative extension. The original summands are unchanged and the added summands are nonnegative. By reciprocity the cross term for $n_1,n_2$ is a character sum in $F$ modulo $\lcm(n_1,n_2)$ over $\F_{q^2}$. The reciprocity sign is trivial since $2r\mid q^2-1$. If $n_1\ne n_2$, some irreducible factor over the extension divides exactly one of the two squarefree polynomials. At that factor the character is nonprincipal. The modulus has degree at most $2D\le d$, so every residue class occurs equally often and the sum vanishes. The diagonal is bounded by $Y\sum_{n\in\mathcal A}|n|^{-1}\le Y(D+1)$.

For the mixed moment put $h=n^{r-1}$, so $\chi(h)=\overline{\chi(n)}$ and $\deg h\le d/20$. The main coefficient of $Y$ in the twisted first moment of \cite{HNV} is
\[
       c_q\sum_{\substack{f\ {\rm monic}\\hf\ \text{an }r\text{th power}}}
              \frac{\rho(hf)}{|f|^{1/2}} .
\]
Here $f=na^r$. All terms are nonnegative and $a=1$ gives $c_q\rho(n)|n|^{-1/2}$. For these twists the two error bounds can both be weakened to
$O_{q,\eps}(q^{(13/7+\eps)d}|h|^{1/10+\eps})$.
On summing against $|n|^{-1/2}$ we obtain
\begin{align}
 \Re\sum_{\chi\in\cC_r(g)} L_q(\half,\chi)\overline{B(\chi)}
 &\ge c_qY\sum_{n\in\mathcal A}\frac{\rho(n)}{|n|}
      -O_{q,\eps}\big(q^{(13/7+\eps)d+(1+5\eps)D}\big).
                                                        \label{mixedlower}
\end{align}
The error is $o(Y)$ for sufficiently small fixed $\eps$. To estimate the sum, factor
\[
 \prod_P(1+\kappa_P u^{\deg P})=
 \frac{1}{1-qu}\prod_P(1-u^{\deg P})(1+\kappa_P u^{\deg P}).
\]
By \eqref{density} the product on the right converges absolutely for $|u|<q^{-1/2}$ and is positive at $u=1/q$. Hence the sum in \eqref{mixedlower} is $cD+O_q(1)$ for a positive $c=c(q)$. Applying Cauchy's inequality to \eqref{shortupper} and \eqref{mixedlower} gives $M_{2,r}(1,1;g)\gg_q YD$, as required.
\end{proof}

An elementary upper bound on this scale is $M_{2,r}(1,1;g)\ll_{q,\eps}X^{1+\eps}$. To see the uniformity, normalize the polynomial by replacing $v$ with $q^{-1/2}v$. Its inverse roots have modulus at most one by the Riemann hypothesis for curves \cite{Rosen}. For $|z|\le1$ and $0<t<1$ we have
$|1-tz|^2-t|1-z|^2=(1-t)(1-t|z|^2)\ge0$.
Taking $t=e^{-1/J}$ and bounding each logarithmic coefficient by both the prime-power sum and the sum over inverse roots gives
\[
 \log|L_q(\half,\chi)|\le O(d/J)+
        \sum_{k\ge1}\frac{e^{-k/J}}{k}\min(q^{k/2},2d).
\]
With $J=\sqrt{\log_q d}$, splitting at $\log_q d$ gives $O_q(\sqrt d+dJe^{-J})$ for the sum. This proves the stated bound on summing over the family. The gap between $X\log X$ and $X^{1+\eps}$ matters for applications to nonvanishing.

\section{First moments over the rational numbers}\label{qone}

Over $\Q$ we use a conductor cutoff or a smooth weight in place of extraction at a fixed degree. We trace the improvement of the quadratic error through the square-root scale, then return to the higher-order Gauss sums. The question in both settings is which terms survive the sieve imposing the desired conductor condition.

\subsection{From a sharp cutoff to a recursive estimate}
For a fundamental discriminant $D$, let $\chi_D=(D/\cdot)$. Jutila \cite{J} proved a first-moment formula of the shape
\[
       \sum_{0<\pm D\le X}^{\rm fund}L(\half,\chi_D)
        =a_\pm X\log X+b_\pm X+O(X^{3/4+\eps}).
\]
The two signs denote separate sums. The length of the central approximate functional equation is of order $X^{1/2}$. A square index $n=l^2$ contributes the harmonic weight $1/l$ and the indicator of $(D,l)=1$. This is the integer analogue of the equal contribution per degree preceding \eqref{flo}. The constant multiplying $X$ also depends on derivatives of the weight and of the arithmetic factors.

Vinogradov and Takhtadzhyan \cite{VT} obtained related results. Goldfeld and Hoffstein \cite{GH} used the Fourier coefficients of Eisenstein series of half-integral weight to study real characters. As Young \cite{Y} points out, the square-root error for the smoothed first moment is implicit in this approach. An unsmoothed formula requires additional control near the endpoints.

Soundararajan \cite[Propositions 1.1--1.3]{S} worked with $\chi_{8d}$, where $d$ ranges over positive odd squarefree integers, and studied twisted moments suited to a mollifier. For an odd twist $\ell=\ell_1\ell_2^2$ with $\ell_1$ squarefree the condition $\ell n=\square$ is equivalent to $n=\ell_1 m^2$. Thus the main term carries the factor $\ell_1^{-1/2}$ and coprimality factors depending on the whole of $\ell$. The distinction persists when one sums over the coefficients of a mollifier. Combining the first and second mollified moments yields the proportion $7/8$ in this family.

The identity $\mu^2(d)=\sum_{a^2\mid d}\mu(a)$ separates two analytic tasks. For small $a$, Poisson summation gives a zero frequency and a tractable transform. For large $a$, Young reorganized the remainder as a sum of shorter shifted and twisted moments. The shift is needed because the weight in the approximate functional equation is given by a Mellin integral. After matching the two main-term calculations, \cite[Theorem 3.4]{Y} gives the iteration
\[
  O(\ell^{1/2+\eps}X^{f+\eps})
    \quad\longmapsto\quad
  O(\ell^{1/2+\eps}X^{(f+1/2)/2+\eps}).
\]
Starting from $f=1$ one obtains $3/4,5/8,\ldots$. A finite number of steps, depending on $\eps$, gives the smoothed error $O(X^{1/2+\eps})$ at $\ell=1$.

\subsection{Squarefreeness below the square-root scale}
Young's iteration reaches the square-root scale. Below it one must retain more of the squarefree sieve. The general functional equation \eqref{cechgeneral} permits the interchange of sums with imprimitive characters, while a second simplification comes specifically from the quadratic order. For a real character $\psi$ and $\Re s>1$ one has
\begin{equation}\label{mob}
 \sum_{d\ {\rm odd}}\frac{\mu^2(d)\psi(d)}{d^s}
 =\prod_{p>2}(1+\psi(p)p^{-s})
 =\frac{L^{(2)}(s,\psi)}{L^{(2)}(2s,\psi^2)} ,
\end{equation}
where the superscript deletes the factor at $2$. Here is the arithmetic simplification specific to this quadratic calculation. Let the modulus of $\psi$ be $m$, allowing imprimitive characters. Then $\psi^2$ is principal modulo $m$, and consequently
\begin{equation}\label{zetared}
 L^{(2)}(2s,\psi^2)=\zeta(2s)\prod_{p\mid 2m}(1-p^{-2s}).
\end{equation}
The modulus depends on the Dirichlet coefficient after interchange. Nevertheless multiplying the whole series by $\zeta(2s)$ removes the same denominator in every summand, leaving only the finite corrections $\prod_{p\mid 2m}(1-p^{-2s})^{-1}$. These corrections must remain in the subsequent average. This is the normalization of \cite[Proposition 3.1]{C3} with the two variables interchanged. The uniformity here concerns the location of the zeta factor. Estimates for the remaining products still have to be uniform in $m$.

There is a second simplification in the dual sum. For a nonprincipal character $\psi$ modulo an odd prime $p$, write $\tau(\psi)=\sum_{a\bmod p}\psi(a)e^{2\pi i a/p}$. At a quadratic prime the classical evaluation gives $\tau(\psi)/\sqrt p=1$ or $i$ according as $p\equiv1$ or $3\bmod4$. A parity correction removes this phase. The modified quadratic Gauss sums in \cite{S,C1,C2} are multiplicative and have explicit prime-power values also at imprimitive moduli. This makes it possible to reorganize the transformed coefficients by Euler products. It is the combination of \eqref{zetared} and this evaluation that gives the quadratic method its particular economy.

Gao and Zhao \cite{GZQ} averaged over odd parameters, including imprimitive characters, with the factor at $2$ removed. Under GRH they obtained a smoothed error $O(X^{1/4+\eps})$. In the primitive family, \cech\ \cite[Theorems 1.2 and 1.3]{C3} proved under RH and GLH that
\begin{equation}\label{cechmain}
 \sum_{d\ {\rm odd}}\mu^2(d)L(\half,\chi_{8d})\Phi(d/X)
 =X P_1(\log X)+X^{1/3}R_1(\log X)+O(X^{1/4+\eps}).
\end{equation}
Here and below descriptions of the degrees of smoothed main terms presume a nonnegative nonzero test function. The matching exponents in \eqref{flo} and \eqref{cechmain} are striking. The proof of \eqref{cechmain} identifies an extra pair of polar divisors in the series with the primitive condition retained.

In our variables the first pair is $s=1$ and $s+w=3/2$. The next pair is
\[
                  3s+w=3/2,\qquad 3s+2w=2 .
\]
Set $w=1/2+\alpha$ and $F_X(s)=X^s\wh\Phi(s)$. The poles of the second pair are $1/3-\alpha/3$ and $1/3-2\alpha/3$. If the singular parts of their residues are $C/\alpha$ and $-C/\alpha$, the contribution from these parts tends to
\[
 \lim_{\alpha\to0}\frac{C}{\alpha}
   \{F_X(1/3-\alpha/3)-F_X(1/3-2\alpha/3)\}
        =\frac C3 F_X'(1/3).
\]
This calculation explains precisely where the logarithm and the derivative of the Mellin transform enter. The finite parts determine the remaining constant. In fact the error under GLH is $O(X^{\beta/2+\eps})$, where $\beta$ is the supremum of the real parts of nontrivial zeros of $\zeta$. The factor $1/2$ in this exponent reflects the argument $2s$ in \eqref{zetared}.

There is a useful progression in \cech's work from real character sums \cite{C0}, through ratios \cite{C1}, to moments with several shifts \cite{C2} and then the refinement for one central value \cite{C3}. A denominator in a ratio introduces M\"obius coefficients at the outset. The estimates needed when the shift in that denominator approaches the critical line are sensitive to negative moments. Compare the function-field treatment in \cite{BFK} and the Hecke analogues in \cite{GZR,GZRprime,GZGaussian}.

\subsection{Which parts persist in higher order?}\label{cechhigher}

Both \eqref{fffunctional} and \eqref{cechgeneral} are available in any order. The simplification after applying it depends on the family. If $\psi$ has exact order $3$, $4$ or $6$, the same squarefree identity \eqref{mob} has $\psi^2$ of order $3$, $2$ or $3$, respectively. As $\psi$ varies, the denominator is in general a varying $L$-function. A single zeta factor no longer clears these denominators.

The natural change of parameters in Section~\ref{parameters} recovers one part of the quadratic calculation. For any character $\psi$ of order $r$ modulo $m$ and $\Re s>1$,
\begin{equation}\label{pfid}
 \sum_{\substack{d\ {\rm odd}\\p^r\nmid d\ \text{for every }p}}
       \frac{\psi(d)}{d^s}
 =\prod_{p>2}\sum_{j=0}^{r-1}\frac{\psi(p)^j}{p^{js}}
 =\frac{L^{(2)}(s,\psi)}
        {\zeta(rs)\prod_{p\mid 2m}(1-p^{-rs})}.
\end{equation}
For ideals one has the corresponding identity with the Dedekind zeta function and the factors at $S$ removed. This identity concerns an unweighted parameter sum. It applies before imposing any additional conductor restrictions such as \eqref{powers}.

The dual phases still vary. For example, over a prime field, if $\psi^2$ is nonprincipal then
\[
 \tau(\psi)^2=J(\psi,\psi)\tau(\psi^2),\qquad
 J(\psi,\psi)=\sum_{a\bmod p}\psi(a)\psi(1-a).
\]
This follows by grouping the two Gauss sum variables according to their sum. The zero sum contributes zero, and a nonzero sum $t$ contributes $\psi^2(t)J(\psi,\psi)$ before the additive character is inserted. In the quadratic case one has instead $\tau(\psi)^2=\psi(-1)p$. Thus \eqref{pfid} restores a common zeta denominator while leaving the higher Gauss sums to be averaged. This explains both the usefulness of \cech's analytic framework beyond order two and the need for additional arithmetic input in orders three, four and six.

\subsection{Higher orders and the rational sieve}
For $r=3,4,6$ define
\[
        M_{1,r}(X;\Phi)=\sum_{c>1}\Phi(c/X)
                      \sum_{\chi\in\X_r(c)}L(\half,\chi).
\]
A central approximate functional equation consists of two pieces of complementary lengths $A$ and $B$, with $AB\asymp c$. The first has coefficients $\chi(n)n^{-1/2}$ and the second has coefficients $\epsilon(\chi)\bar\chi(n)n^{-1/2}$, up to smooth weights. The $r$th powers in the first piece give a convergent sum $\sum_l l^{-r/2}$. The root number in the other piece varies with the conductor. Its Gauss sum satisfies a twisted multiplicativity law, and metaplectic Eisenstein series supply the relevant continuation and residues \cite{Kub,Pat,BB}.

A rational Dirichlet character may be parametrized over a quadratic extension without turning its $L$-series into a Hecke $L$-series over that extension. For instance, above a split prime $p=\pi\bar\pi$ a squarefree Gaussian parameter may contain both $\pi$ and $\bar\pi$. Their quartic symbols on rational units are conjugates. The local character on rational units is then principal, so the primitive conductor on restriction loses the factor $p$. The additional condition on a parameter $a$ has indicator
\begin{equation}\label{rationalsieve}
                 \sum_{\substack{d\in\Z_{>0}\\a\in d\cO_K}}\mu(d).
\end{equation}
It is this sum, together with the rational frequencies of norm $n^2$, that complicates the rational family. The same issue occurs over the Eisenstein integers.

Baier and Young \cite{BY} obtained a cubic first moment with error $O(X^{37/38+\eps})$. Their method combines estimates for cubic characters with an average of Gauss sums. For the quartic family Gao and Zhao \cite{GZ4D} obtained the exponent $9/10$ under the stated Lindel\"of hypothesis. The double Dirichlet series in \cite{GZD} gives, under GLH, the common formula
\begin{equation}\label{gzformula}
 M_{1,r}(X;\Phi)=C_r\wh\Phi(1)X+
       O(X^{\theta_r+\eps}),\qquad \theta_r=\frac{2r+1}{2r+2}.
\end{equation}
The exponents $7/8,9/10,13/14$ all exceed the respective candidate exponents $1/2+1/r$. A contour justified by \eqref{gzformula} alone does not detect the Gauss sum residue.

\subsection{A simple pole and a double pole}
Retaining the sign of \eqref{rationalsieve} and estimating the sieve variable together with the frequency produces a quotient of $L$-functions. In the next three results GRH is used for Dirichlet and finite-order Hecke $L$-functions over the relevant quadratic fields, $\Q(\sqrt{-3})$ for orders three and six and $\Q(i)$ for order four. In particular GRH controls reciprocals when moving the auxiliary contours.

In the cubic case \cite[Theorem 1.1]{HN} gives
\begin{equation}\label{q3}
 M_{1,3}(X;\Phi)=C_3\wh\Phi(1)X+B_3\wh\Phi(5/6)X^{5/6}
                              +O(X^{23/28+\eps}).
\end{equation}
The secondary coefficient is negative. Its expression contains $\zeta(5/6)$ times positive factors. Compare \eqref{ffcube}. The distance $1/84$ between the residue and the exponent in the error occurs on both sides, with different hypotheses and different dependence on the averaging parameter.

For orders four and six the intermediate improvement in \cite{H46} gives exponents $49/58$ and $23/26$. The boundaries $58\Re s+40\Re w=69$ and $26\Re s+20\Re w=33$ give these values on setting $w=1/2$. Neither crosses the respective candidate pole. A second transformation in the quartic case \cite{HQ} exposes the additional divisor. Write $u=s+w$ and $v=1-w$. In addition to the Gauss sum pole $u=5/4$, a factor $m^{2-2u}$ in the transformed rational frequency sum leads to $v+2u=3$. Consequently
\[
   (s+w-5/4)(2s+w-2)\big|_{w=1/2}=2(s-3/4)^2.
\]
After the local calculation at the intersection, the result is
\begin{equation}\label{q4}
 M_{1,4}(X;\Phi)=C_4\wh\Phi(1)X+
             X^{3/4}\mathcal P_{3/4}(B_2,B_1;\Phi)+O(X^{7/10+\eps}),
             \quad B_2<0.
\end{equation}

Parity enters twice. Projection to $\chi(-1)=(-1)^j$ pairs the frequencies $n$ and $-n$. The identity $(1+i)^4=-4$ gives the two positive lists $l^4$ and $4l^4$ for the principal contribution. The factor $(1+(-1)^j4^{-w})/2$ therefore assigns $3/4$ of the leading term to the even characters and $1/4$ to the odd ones. At the secondary pole the split is more extreme. The entire logarithmic term belongs to the even characters. This does not determine the odd contribution to the constant at order $X^{3/4}$.

The arithmetic behind this last assertion can be stated as a mean value in its own right. Let $\rho_j(m)$ be the parity-projected quartic residue at $5/4$ in the normalization of \cite[Theorem 1.2]{HQ}. With $a(m)=\prod_{p\mid m,\ p\equiv1\bmod4}p/(p+2)$, the result under the same hypotheses has the form
\[
 \sum_{m\ge1}a(m)\rho_j(m)V(m/Y)
 =a_j\wh V(3/4)Y^{3/4}+b_j\wh V(1/2)Y^{1/2}
    +O(Y^{1/4+\eps})
\]
for smooth compactly supported $V$, where $a_0,a_1>0$ and $b_0<0=b_1$. The second coefficient in this auxiliary average detects the logarithm in \eqref{q4}. Estimates for squares of theta coefficients over all Gaussian integers concern a different sum. Up to norm $Y$ there are only $\lfloor\sqrt Y\rfloor$ positive rational integers. Even a precise quadratic mean over the larger set need not detect a signed average on this subset. Relevant local and mean-value results are developed in \cite{Suz,EP,DDHL,DFDH}.

\subsection{Comparison of the first moments}

\begin{table}[htbp]
\caption{First moments in the two base fields. The entries display terms below the leading polynomial times $X$. A dash means that the cited formula resolves only the leading part. The error is $O(X^{\theta+\eps})$. The scales and hypotheses are those of the indicated formulas.}\label{firsttab}
\small\centering
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}clclc@{}}
\toprule
$r$ & $\F_q(T)$ & $\theta$ & $\Q$ (conditional) & $\theta$\\
\midrule
$2$& $X^{1/3}R_1(\log X)$ \eqref{flo}&$1/4$&
$X^{1/3}R_1(\log X)$ \eqref{cechmain}&$1/4$\\
$3$& $X^{5/6}\mathcal B_q(g)$ \eqref{ffcube}&$23/28$&
$X^{5/6}B$ \eqref{q3}&$23/28$\\
$4$& $X^{3/4}(\alpha_jg+\beta_j)$ \eqref{ffquart}&$8/11$&
$X^{3/4}R_1(\log X)$ \eqref{q4}&$7/10$\\
$6$& \textemdash\ \eqref{ffsextic}&$13/14$&\textemdash\ \cite{H46}&$23/26$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{firsttab} uses RH and GLH in the first rational row and GRH in the other rational rows. The polynomials and the constant $B$ absorb the smooth weight. The quadratic parallel concerns two logarithms and the scale $1/3$. In order three the periodic coefficient over the function field replaces a single real coefficient over $\Q$. In order four, the logarithm in the lower term survives in both fields. The two appearances of a double pole can be compared without identifying the local constants.

\section{Absolute second moments over the rational numbers}\label{qtwo}

The rational first moments in Table~\ref{firsttab} resolve several terms below order $X$. For the absolute second moment the quadratic family again supplies a benchmark. In the higher-order families even the coefficient of $X\log X$ requires further analysis. We separate the unconditional upper bounds, conditional estimates of order of magnitude and conjectural asymptotics.

\subsection{The quadratic family}
For a smooth weight on the positive odd squarefree integers, Sono \cite{Sono} obtained
\begin{equation}\label{sono}
 \sum_{d\ {\rm odd}}\mu^2(d)|L(\half,\chi_{8d})|^2\Phi(d/X)
       = X P_3(\log X)+O(X^{1/2+\eps}).
\end{equation}
One explanation for the cubic polynomial is the local identity \eqref{diagseries}. Another comes from the shifted product $L(1/2+\alpha,\chi_{8d})L(1/2+\beta,\chi_{8d})$. In its square diagonal the exponent pairs $(2,0),(1,1),(0,2)$ give the product
\[
   \zeta(1+2\alpha)\zeta(1+\alpha+\beta)\zeta(1+2\beta)
\]
up to regular factors. Each application of the functional equation changes a shift to its negative. The apparent poles in the individual terms must be combined before taking $\alpha,\beta\to0$. The shifted multiple Dirichlet series of \cech\ \cite[Corollary 1.5]{C2} gives an error exponent $3/4$ directly at the centre for $k=2$. The sharper error in \eqref{sono} uses a recursive treatment of squarefreeness. The two results illustrate the distinction between flexibility in the shifts and precision at a single point.

\subsection{Cubic, quartic and sextic characters}
For $r=3,4,6$ put
\[
 S_{r,k}(X)=\sum_{1<c\le X}\sum_{\chi\in\X_r(c)}|L(\half,\chi)|^{2k},
 \qquad S_r(X)=S_{r,1}(X).
\]
Baier and Young \cite[Theorems 1.3 and 1.5]{BY} give
$S_3(X),S_6(X)\ll X^{6/5+\eps}$. Their sextic bound allows all primitive characters satisfying $\chi^6=\chi_0$ and applies to the subfamily \eqref{powers} by positivity. For the quartic case Gao and Zhao \cite[Theorem 1.3]{GZ4D} give $S_4(X)\ll X^{7/6+\eps}$. The large sieve controls the mean square of a Dirichlet polynomial whose length is about the square root of the conductor. Passing to a quadratic extension changes the norm of an integer $m$ to $m^2$. This changes the range in the large sieve precisely where the second moment requires cancellation.

The shifted moment problem asks for joint bounds at several points on the critical line. Gao and Zhao studied such bounds for cubic and quartic Dirichlet characters \cite{GZhigher}. For the function-field side see their work on quadratic characters \cite{GZmom,GZshift} and the cubic estimates of Darbar, Dey and Maiti \cite{DDM}. The dependence on the differences of the shifts measures how the estimate changes when two factors approach the same point.

For $r=3,4$, Gao and Zhao \cite[Theorem 1.5]{GZbounds} proved under GRH that for fixed $k>0$,
\begin{equation}\label{GZk}
                    S_{r,k}(X)\asymp_k X(\log X)^{k^2}.
\end{equation}
The upper bounds use short prime sums and a subdivision according to the first block on which an approximation becomes large, following Soundararajan \cite{Sound09} and Harper \cite{Har}. The lower bounds use twisted moments. At $k=1$ this supplies the logarithmic degree. Identifying the coefficient of $X\log X$ also requires an arithmetic calculation. We give a candidate for this factor in Section~\ref{conjectures}.

\begin{table}[htbp]
\caption{Untwisted absolute second moments. The function-field entries use Table~\ref{scales}. In the rational rows the quadratic weight is smooth and the other cutoffs are sharp. A dagger denotes an unpublished assertion.}\label{tabtwo}
\small\centering
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
Family & Formula or bound & Source\\
\midrule
$\F_q(T)$, order $2$ & $\#\cH_{2g+1}P_3(g)+O(X^{1/2+\eps})$ & \cite{BF}\\
Order $3$ & $\ll X(\log X)^{1+\eps}$ & \cite{DFLn}\\
Order $3^\dagger$ & $q^{g+2}(d_{(1,1)}g+O_q(\sqrt g))$ & \cite{MF}\\
Orders $4,6$ & $X\log X\ll M_2\ll X^{1+\eps}$ & Proposition~\ref{lower} and text\\
\midrule
$\Q$, order $2$ & $XP_3(\log X)+O(X^{1/2+\eps})$ & \cite{Sono}\\
Order $3$ & $\ll X^{6/5+\eps}$ & \cite{BY}\\
Order $4$ & $\ll X^{7/6+\eps}$ & \cite{GZ4D}\\
Order $6$ & $\ll X^{6/5+\eps}$ & \cite{BY}\\
Orders $3,4$ & $\asymp X\log X$ under GRH & \cite{GZbounds}\\
\bottomrule
\end{tabularx}
\end{table}

Table~\ref{tabtwo} collects the untwisted results. It is important here that the weight, the character family and the type of second moment all agree. In particular, the quadratic polynomial degrees agree across the fields after converting $g$ to $\log X$. In order three the function-field formula from the unpublished manuscript is stated separately from the published upper bound.

\section{Hecke averages over fields containing roots of unity}\label{hecke}

In \eqref{changefield} the ideal parameter still represented a Dirichlet character on the rational integers. We now replace the inner series by a Hecke $L$-series. This changes the diagonal, and the extra choice of how to order the ideal parameters affects even the family size. We first count the parameters and then compare the two moments.

\subsection{The index of summation}
Let $K$ be a number field, let $S$ contain the archimedean places and the primes at which the construction is ramified, and write $I(S)$ for the nonzero integral ideals prime to $S$. Write $\chi_\fa$ for the residue character attached to $\fa$ with the specified local choices, and $L^S$ for the $L$-function with the finite Euler factors in $S$ omitted. Put $V_1(\chi)=L^S(\half,\chi)$ and $V_2(\chi)=|L^S(\half,\chi)|^2$. A typical average is
\begin{equation}\label{HSF}
 H_j(X;W)=\sum_{\fa\in I(S)}\mu_K^2(\fa)
                   V_j(\chi_\fa)\,W(\N\fa/X).
\end{equation}
We take $W$ smooth, nonnegative and nonzero, supported in the range of the cited theorem. Both the character parameter and the inner coefficients are ideals. In a quadratic field both primes over a split rational prime may divide $\fa$.

For cubic characters write a cubefree ideal as $\fd\fc^2$ with $\mu_K^2(\fd\fc)=1$. Up to factors at $S$, the three sums
\[
 \sum_{\N\fd(\N\fc)^2\le X}(\cdots),\qquad
 \sum_{\N\fd\,\N\fc\le X}(\cdots),\qquad
 \sum_{\N\fd(\N\fc)^2\le X}2^{\omega(\fc)}(\cdots)
\]
are respectively an unweighted parameter sum, a conductor sum and a weighted parameter sum. Fixing $\fc$ with $\N\fc$ large gives different lengths in $\fd$ in the first two sums. An asymptotic in one ordering cannot be converted into another by changing the letter used for the height.

The effect can be measured before introducing an $L$-function. Count each reduced parameter once, without a ray class restriction, and let $\zeta_K^S$ omit the finite factors in $S$. For $\Re s>1$,
\begin{align}
 \sum_{\fa\ {\rm squarefree}}(\N\fa)^{-s}
   &=\frac{\zeta_K^S(s)}{\zeta_K^S(2s)},\nonumber\\
 \sum_{\fa\ r\text{th-power-free}}(\N\fa)^{-s}
   &=\frac{\zeta_K^S(s)}{\zeta_K^S(rs)},\label{heightsK}\\
 \sum_{\fa\ r\text{th-power-free}}(\N\rad(\fa))^{-s}
   &=\prod_{\fp\notin S}\big(1+(r-1)(\N\fp)^{-s}\big).\nonumber
\end{align}
All three sums are over $I(S)$. The first two series have simple poles with different residues for $r>2$. The last is $(\zeta_K^S(s))^{r-1}$ times a product absolutely convergent for $\Re s>1/2$ and positive at $1$. Mellin inversion for a smooth weight therefore gives a count of order $X(\log X)^{r-2}$ in the last line. Restricting every positive exponent to be coprime to $r$ replaces $r-1$ by $\varphi(r)$ in the product. These counts concern ideals before any further projection onto a specified global order or ray class.

For example, cubefree parameters ordered by norm give a count of order $X$, whereas ordering the same parameters by conductor gives order $X\log X$. This extra logarithm comes entirely from the two choices at a conductor prime. It is independent of the logarithm from the diagonal of an absolute square. In \eqref{changefield} only split rational primes contribute, accounting for the simple pole of the rational count in \eqref{countQ} below.

\subsection{The first moment off the central line}
Over $K=\Q(\sqrt{-3})$ Luo \cite{Luo} considered squarefree Eisenstein integers $a\equiv1\pmod9$ and obtained the error exponent $21/22$ for the first moment. Hamdar \cite[Theorem 1.2]{Ham} proved for this family and fixed real $0\le w\le1$, $w\ne1/3$, a formula of the shape
\begin{equation}\label{ham}
 C_w\wh W(1)X+E_w\wh W(4/3-w)X^{4/3-w}
       +O(X^{(11-6w)/10+\eps}).
\end{equation}
Here the test function has compact support in $(0,1)$. At $w=1/2$ the error exponent is $4/5$, below $5/6$. At $w=1/3$ the two powers coincide and the main term becomes $X$ times a linear polynomial in $\log X$. The asymmetric approximate functional equation allows the cubic large sieve to be used on one side and a sum of Kubota residues on the other. The dependence on the splitting parameter cancels in the main calculation. The change at $1/3$ is the number-field counterpart of the transition in \cite{DM}.

Gao and Zhao studied a Gaussian quartic family with squarefree $a\equiv1\bmod16$ \cite{GZ4}, prime moduli \cite{GZp}, and averages over ray class characters and general parameters in imaginary quadratic fields \cite{GZH}. In the last setting the higher-order error at the centre reaches $X^{1/2+1/r+\eps}$. A bound at the candidate scale still allows a simple-pole contribution of that size. For prime moduli the difference between a signed average and cancellation in absolute value is especially important, as illustrated by work on Kummer sums of Heath-Brown and Patterson \cite{HBP} and Dunn and Radziwi\l\l\ \cite{DR}.

\subsection{The sieve in the second moment}
Diaconu \cite{Dia} studied second moments of higher-order Hecke $L$-series and predicted a secondary term in the cubic problem. There are two distinct approaches to the squarefree condition. Chantal David, Alexandre de Faveri, Alexander Dunn and Joshua Stucky \cite{DFDS} evaluate mollified moments on the cubic progression $a\equiv1\bmod9$. They use Patterson's arithmetic information on cubic theta coefficients, Heath-Brown's cubic large sieve \cite{HB} and a second-moment bound for cubic Dirichlet series. Setting the mollifier to one, their Corollary~1.7 gives a linear polynomial times $X$ with error $O(X^{5/6+\eps})$. Likewise Castillo, de Faveri and Dunn \cite[Corollary 1.8]{CDD} obtain a power saving for squarefree Gaussian parameters $a\equiv1\bmod(1+i)^7$ with a fixed infinity type.

DIPP \cite[Proposition 6.3.2]{DIPP} begin with a system of functional equations for corrected multiple Dirichlet series. At a prime where a parameter has a repeated factor the corrected coefficient may differ from the desired one. Removing the correction therefore entails a further average. The dependence on the imposed local conditions governs how far that average converges after continuation. DIPP give twisted first and second moments for squarefree ideals, and separate results with $r$th-power-free parameters. Their number-field setting uses $\mu_{2r}\subset K$ and a prescribed exceptional set $S$. Theorems B and E of \cite{DIPP} illustrate the effect on the first moment. The error falls below $X^{1/2+1/r}$ for $r=3$ in the squarefree case and for $3\le r\le6$ in the $r$th-power-free case. Simplifying the parameter need not improve the final error. The power-free second moment includes a multiplicative weight. For $r=3,4$ the weighted problem admits lower-order terms at a precision that need not be available from the same estimates for the squarefree family.

A decisive input for the cubic squarefree problem is the following estimate of de Faveri \cite[Theorem 1.2]{dF}. For a fixed unitary Hecke character $\psi$,
\begin{equation}\label{bilin}
 \sum_{\substack{\N\fd\le A,\ \N\fc\le B\\ \fd,\fc\in I(S)}}
 \mu_K^2(\fd\fc)|L(\half,\psi\chi_{\fd\fc^2})|^2
      \ll_{\psi,\eps}(AB)^{1+\eps}.
\end{equation}
The saving is significant when the two parameters are comparable. Inserting \eqref{bilin} into the sieve of DIPP gives the continuation needed to cross $5/6$. An estimate for $\fc=1$ leaves most terms of the sieve untreated. Higher-order large sieves and the limitations imposed by nonorthogonality are discussed in \cite{BGL,DFDH,dF}.

\subsection{The secondary polynomial and its leading coefficient}
For the squarefree cubic family and the local hypotheses of \cite[Theorem 1.3]{dF}, including all primes ramified in $K/\Q$ in $S$, one has
\begin{equation}\label{hecke2}
 H_2(X;W)=XP_W(\log X)+X^{5/6}Q_W(\log X)
                          +O(X^{3/4+\eps}).
\end{equation}
Here $W$ has compact support in $(1,2)$. The polynomials have degree at most one. The continuation argument allows $Q_W$ to vanish. In the natural Eisenstein family the separate arithmetic evaluation in \cite[Theorem 1.2]{HN} gives a positive leading coefficient of $Q_W$. This assertion is unconditional, although \eqref{q3} in the same paper assumes GRH.

For precision, take the primary generator congruent to $1\bmod3$ of every squarefree ideal prime to $3$ in $\Q(\sqrt{-3})$, and omit the Euler factor over $3$. A twisted version of the left side has the form
\[
 H_2(\bs;X,W)=\sum_{\fa\in I(S)}\mu_K^2(\fa)
 \chi_\fa(\bs)|L^S(\half,\chi_\fa)|^2 W(\N\fa/X).
\]
The untwisted series is obtained at $\bs=\cO_K$. At a prime dividing a twist, an exponent divisible by three still forces that prime to be omitted from the parameter. At the unit ideal the products over such primes are empty. Denoting the two Laurent coefficients at $1$ by $C,D$ and those at $5/6$ by $A,E$, the trivial twist gives
\begin{equation}\label{hector}
 H_2(\cO_K;X,W)=X\mathcal P_1(C,D;W)+
                       X^{5/6}\mathcal P_{5/6}(A,E;W)
                       +O(X^{3/4+\eps}).
\end{equation}
Here $C,A>0$. The assertion about $A$ requires pairing the residues with the sieve still present. A zero in an auxiliary zeta quotient means that its derivative can contribute to the final Laurent coefficient. Specializing each unsieved factor at the pole too early can lose this contribution. Formula \eqref{resrule} also shows why the sign of $A$ alone does not specify the sign of the constant at the second power.

\begin{table}[htbp]
\caption{Selected unconditional Hecke moment formulas with smooth weights. Write $L=\log X$. The exponent $\theta$ means an error $O(X^{\theta+\eps})$. Constants and polynomials are specific to each row.}\label{tabhecke}
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}Ylll@{}}
\toprule
Family & Terms retained & $\theta$ & Source\\
\midrule
Cubic first, $a\equiv1\bmod9$ & $CX+BX^{5/6}$ & $4/5$ & \cite{Ham}\\
Cubic second, $a\equiv1\bmod9$ & $XP(L)$ & $5/6$ & \cite{DFDS}\\
Cubic second, squarefree, $L^S$ & $XP(L)+X^{5/6}Q(L)$ & $3/4$ & \cite{dF,HN}\\
Quartic second, Gaussian progression & $XP(L)$ & $1-\delta$ & \cite{CDD}\\
Quartic second, $\mu_8\subset K$ & $XP(L)$ & $56/65$ & \cite{dF}\\
Sextic second, $\mu_{12}\subset K$ & $XP(L)$ & $51/56$ & \cite{dF}\\
\bottomrule
\end{tabularx}
\end{table}

In the last two rows the squarefree series is the one in \cite[Theorem 1.4]{dF}, with the required primes in $S$. For $r\ge5$ the exponent there is $1-(r-1)/(2(r+1)(r-2))$. The Gaussian field does not contain $\mu_8$, and $\Q(\sqrt{-3})$ does not contain $\mu_{12}$. Thus these rows cannot supply exponents for those smaller fields without additional arguments.

\section{Twists and nonvanishing}\label{nonv}

The preceding sections distinguish a moment at the unit twist from a formula uniform in the twist. Nonvanishing is one reason this distinction matters. It depends on how much of the twisted family can be averaged before the accumulated errors reach the main term.

For a short Dirichlet polynomial $B(\chi)=\sum b_n\chi(n)$, Cauchy's inequality gives
\begin{equation}\label{mollineq}
 \sum_{L_\chi\ne0} w_\chi
 \ \ge\ \frac{|\sum_\chi w_\chi L_\chi B(\chi)|^2}
              {\sum_\chi w_\chi |L_\chi B(\chi)|^2}
\end{equation}
when the denominator is positive. The numerator requires a sum of twisted first moments. The denominator involves a double sum of twisted absolute second moments. In a family of size comparable to $X$, taking $B=1$ with a first moment of size $X$ and a second moment of size $X\log X$ yields only a lower bound of order $X/\log X$.

Suppose that after division by family size the second moment has error bounded by $E(h_1,h_2;X)$ for each twist. A sufficient condition for a negligible total error after mollification is
\[
       \sum_{h_1,h_2}|b_{h_1}b_{h_2}|E(h_1,h_2;X)=o(1).
\]
The condition can fail even when $E(h_1,h_2;X)$ tends to zero for every fixed pair. An upper bound on the whole mollified moment can be more useful here than a two-term expansion at a single twist.

In the non-Kummer cubic family \dfl\ \cite{DFLn} applied a mollified first moment and upper bounds for mollified moments to prove positive-proportion nonvanishing. A different method in \cite{HNV} uses a product of truncated exponentials, following the polynomial construction of Gao and Zhao \cite{GZcut}. On the set where every prime block is small the construction bounds the weighted central value pointwise. An estimate for the contribution of the first exceptional block then gives a positive lower bound for the count. This yields a lower limit exceeding $\exp(-\exp(66))$ for each of the three non-Kummer families in Table~\ref{scales}. The point is that this bound is independent of the degree.

For $q\equiv1\bmod 2r$ and the single-symbol family of monic squarefree parameters, \dfl\ \cite{DFLk} instead use one-level density and obtain at least $1/6$ in the cubic case. An explicit formula makes the support of the Fourier transform of the test function the limiting quantity in this method. In a mollifier argument the corresponding limitation is the range of twists over which errors can be summed.

Over $\Q$, \eqref{GZk} by itself yields, for fixed $k>0$, a lower bound of order $X(\log X)^{-2k^2}$ by applying Cauchy's inequality to $|L_\chi|^{2k}$. The implicit constant depends on $k$. Gao and Zhao \cite[Theorem 1.6]{GZbounds} use additional information to prove a positive proportion for the cubic and quartic families under GRH. In the cubic Hecke progression of Table~\ref{tabhecke}, the unconditional result of \cite{DFDS} is at least $14\%$. For quartic Hecke characters see \cite{CDD}, and for higher orders see \cite{DIPP}.

\section{Conjectures for number fields and open questions}\label{conjectures}

We return to the three choices in Section~\ref{families}. The local conductor counts supply a common measure for the two moments. The powers in the first moment and the ratios of powers in the absolute second moment then give different Euler products. In particular a conjecture for all characters of exact order six, without condition \eqref{powers}, would require different counting factors. Our statements for $\Q$ concern the smoothed moments with fixed $\Phi\in C_c^\infty(0,\infty)$, $\Phi\ge0$, $\Phi\not\equiv0$. For $r=3,4,6$ put
\[
 M_{2,r}(X;\Phi)=\sum_{c>1}\Phi(c/X)
                  \sum_{\chi\in\X_r(c)}|L(\half,\chi)|^2.
\]
The arguments distinguish this notation from \eqref{twodef}. At order two, $M_{1,2}(X;\Phi)$ and $M_{2,2}(X;\Phi)$ denote the left sides of \eqref{cechmain} and \eqref{sono}, with height $d$. All conjectures in this section are meant without RH, GRH or GLH. The leading coefficients for higher orders are derived from the local densities independently of the secondary terms.

\subsection{The arithmetic measure for rational conductors}
For $r=3,4,6$ define $\mathcal L_r=\{p:p\equiv1\bmod r\}$ and
\begin{equation}\label{countQ}
 D_r(s)=\prod_{p\in\mathcal L_r}(1+2p^{-s}),\qquad
 \Delta_r=\mathop{\rm Res}_{s=1}D_r(s),\qquad
 \nu_r(p)=
 \begin{cases}
 (1+2/p)^{-1},&p\in\mathcal L_r,\\
 1,&p\notin\mathcal L_r .
 \end{cases}
\end{equation}
Indeed, the admissible conductors are squarefree, and at each prime in $\mathcal L_r$ the cyclic group of units admits precisely $\varphi(r)=2$ characters of order $r$. Thus $D_r(s)-1$ is the counting series. The splitting character $\eta$ of $\Q(\mu_r)$ gives a factorization $D_r(s)=\zeta(s)L(s,\eta)E_r(s)$, with $E_r$ regular for $\Re s>1/2$ and $E_r(1)>0$. At a split prime the local correction is $(1+2p^{-s})(1-p^{-s})^2$ and at an inert prime it is $1-p^{-2s}$. The finitely many ramified primes are matched separately. Hence $\Delta_r>0$ and $\nu_r(p)$ is the limiting probability of avoiding $p$ in the conductor. This also follows by applying a Tauberian theorem to the series with the factor at $p$ deleted. In particular
\[
          \Delta_3=\Delta_6,\qquad \nu_3(p)=\nu_6(p)
\]
since $\mathcal P_3=\mathcal P_6$. The two families have the same conductor counts. Their central moments nevertheless have different diagonal factors.

\subsection{First moments, order by order}
The positive integer $r$th powers in the first sum of an approximate functional equation suggest the convergent product
\begin{equation}\label{Cpred}
  \mathfrak C_r=\Delta_r\sum_{l\ge1}
          \frac{\prod_{p\mid l}\nu_r(p)}{l^{r/2}}
       =\Delta_r\prod_p\left(1+\frac{\nu_r(p)}{p^{r/2}-1}\right)
       \qquad(r=3,4,6).
\end{equation}
The factor $\nu_r(p)$ occurs once, regardless of the exponent of $p$ in $l$. In particular \eqref{Cpred} predicts $\mathfrak C_3>\mathfrak C_6$. At order two the analogous harmonic sum is divergent, in keeping with \eqref{cechmain}.

\begin{conjecture}[Rational first moments]\label{cfirst}
With $L=\log X$, the following asymptotic expansions hold.
\begin{align*}
 M_{1,2}(X;\Phi)&=XP_{1,\Phi}(L)+X^{1/3}R_{1,\Phi}(L)+o(X^{1/3}),\\
 M_{1,3}(X;\Phi)&=\mathfrak C_3\wh\Phi(1)X+B_3\wh\Phi(5/6)X^{5/6}+o(X^{5/6}),\\
 M_{1,4}(X;\Phi)&=\mathfrak C_4\wh\Phi(1)X+
       X^{3/4}\mathcal P_{3/4}(B_2,B_1;\Phi)+o(X^{3/4}),\\
 M_{1,6}(X;\Phi)&=\mathfrak C_6\wh\Phi(1)X+o(X).
\end{align*}
The two polynomials for the quadratic family in the first line are the linear polynomials of \eqref{cechmain}. The constants in the secondary terms for orders three and four are those in \eqref{q3} and \eqref{q4}.
\end{conjecture}

For orders two, three and four the problem is to remove the hypotheses from the cited formulas. Even the leading sextic assertion has a different status from an expansion at $2/3$. We isolate the more speculative statement.
\begin{conjecture}[Sextic refinement]\label{sixhyp}
For the family $\X_6(c)$ the remainder after the leading term is
\[
           X^{2/3}\mathcal P_{2/3}(b_6,a_6;\Phi)+o(X^{2/3})
\]
for real constants $a_6,b_6$, independent of $\Phi$, with $(a_6,b_6)\ne(0,0)$.
\end{conjecture}

The supporting evidence for the exponent is the expected divisor $s+w=7/6$ of the sextic Gauss sum contribution. A single simple pole would give $b_6=0$. The quartic calculation shows why the multiplicity after rational averaging needs separate study. The conjecture presumes survival of the residue, at most a double pole, and the absence of other intervening terms. None of these three assertions follows from the bound $23/26$ in \cite{H46}. In particular the weight in \eqref{rationalsieve} can cancel a residue present over an extension field.

\subsection{Absolute second moments, order by order}
The quadratic case already has the unconditional expansion \eqref{sono}. We therefore use it as a benchmark. For the other three orders the expected coefficient can be calculated without the secondary terms of the first moment. The diagonal condition is that $n/m$ be an $r$th power in the positive rationals. Counting the conductors coprime to $nm$ gives the model series
\begin{align}
 Z_r(z)&=\sum_{\substack{n,m\ge1\\ n/m\in(\Q_{>0})^r}}
       \frac{\prod_{p\mid nm}\nu_r(p)}{(nm)^{1/2+z}}
       =\zeta(1+2z)G_r(z),\qquad \Re z>0,\label{diagQ}\\
 G_r(z)&=\prod_p\left((1-\nu_r(p))(1-x_p^2)
             +\nu_r(p)\frac{1+x_p^r}{1-x_p^r}\right),
 \qquad x_p=p^{-1/2-z}.\nonumber
\end{align}
Indeed the constant term is always admitted. The other terms in \eqref{diagseries} require $p$ to be absent from the conductor, even when $n$ and $m$ have the same positive valuation. Removing the local zeta factor gives \eqref{diagQ}. The remaining product converges absolutely in a neighbourhood of zero, since $1-\nu_r(p)\ll p^{-1}$. Set
\begin{equation}\label{Apred}
 \mathfrak A_r=\Delta_rG_r(0)
  =\Delta_r\prod_p\left(1-\frac{1-\nu_r(p)}p
                         +\frac{2\nu_r(p)}{p^{r/2}-1}\right).
\end{equation}

To check the normalization, a symmetric approximate functional equation for the absolute square has two equal parts. For a character of parity $j$ the diagonal model for their sum uses the kernel
\[
 2(c/\pi)^z
 \left(\frac{\Gamma((1/2+j+z)/2)}{\Gamma((1/2+j)/2)}\right)^2
  Z_r(z)\frac{U(z)}z ,
\]
with $U$ even, entire, rapidly decreasing on vertical lines and $U(0)=1$. The residue of $\zeta(1+2z)$ is $1/2$, so the coefficient of $\log c$ is $G_r(0)$ for either parity. Integrating $\log c$ against $\Phi(c/X)$ explains the derivative in \eqref{resrule}. This calculation replaces a family average by its fixed-index limit. Its use for indices growing with $X$, and the cancellation outside the diagonal, are precisely the analytic issues left open by the model.

\begin{conjecture}[Rational absolute second moments]\label{csecond}
For each $r=3,4,6$ there exist a real constant $\mathfrak B_r$ and a number $\delta_r>0$, independent of $\Phi$, such that
\begin{align*}
 M_{2,3}(X;\Phi)&=X\mathcal P_1(\mathfrak A_3,\mathfrak B_3;\Phi)
                      +O_{\Phi,\eps}(X^{1-\delta_3+\eps}),\\
 M_{2,4}(X;\Phi)&=X\mathcal P_1(\mathfrak A_4,\mathfrak B_4;\Phi)
                      +O_{\Phi,\eps}(X^{1-\delta_4+\eps}),\\
 M_{2,6}(X;\Phi)&=X\mathcal P_1(\mathfrak A_6,\mathfrak B_6;\Phi)
                      +O_{\Phi,\eps}(X^{1-\delta_6+\eps}).
\end{align*}
The leading coefficients are given by \eqref{Apred}.
\end{conjecture}

The conjecture has a consequence independent of the choice of $\Phi$. It gives
\[
 \lim_{X\to\infty}\frac{M_{2,3}(X;\Phi)}{M_{2,6}(X;\Phi)}
   =\frac{\mathfrak A_3}{\mathfrak A_6}>1.
\]
The inequality holds term by term in the convergent products since the avoidance probabilities coincide. The contribution from $n=m$ alone would give a ratio of one. The pairs with $n/m$ a nontrivial perfect power explain the strict inequality. The constants $\mathfrak B_r$ may also involve contributions that the leading diagonal calculation cannot determine.

Table~\ref{predtable} summarizes the predicted scales over $\Q$ and records how much is known for the second moment. The comparison concerns unnormalized sums.

\begin{table}[htbp]
\caption{Leading scales of the rational sums. The quadratic entry uses $d$ in $\chi_{8d}$. The higher orders use \eqref{powers}. The last column concerns the absolute second moment.}\label{predtable}
\centering\small
\begin{tabularx}{\linewidth}{@{}cllY@{}}
\toprule
$r$ & $M_1$ & $M_2$ & Status of $M_2$\\
\midrule
$2$ & $X\log X$ & $X(\log X)^3$ & Polynomial known \cite{Sono}\\
$3$ & $X$ & $X\log X$ & Order under GRH \cite{GZbounds}\\
$4$ & $X$ & $X\log X$ & Order under GRH \cite{GZbounds}\\
$6$ & $X$ & $X\log X$ & Predicted in Conjecture~\ref{csecond}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Predictions for ideal averages}
For comparison take the residue-symbol family of \cite{DIPP} with fixed $K\supset\mu_{2r}$, the prescribed local choices, and $S$ containing also the primes ramified over $\Q$. We give predictions for the squarefree normalization \eqref{HSF}, followed by their interpretation for the natural parameters \eqref{powerfree}. Take $W\ge0$ smooth and nonzero with compact support in $(1,2)$. In the quadratic case the corresponding symplectic prediction for a full quadratic family is $X$ times polynomials of degrees one and three in $\log X$ for $H_1$ and $H_2$, respectively. One needs to specify the local conditions to compare their coefficients with a particular quadratic formula \cite{GZR,GZGaussian}.

\begin{conjecture}[Secondary scales for squarefree Hecke averages]\label{ck}
Let $\beta_3=5/6$, $\beta_4=3/4$ and $\beta_6=2/3$. For the above families of orders $3,4,6$ we expect
\begin{align*}
 H_1(X;W)&=c_r\wh W(1)X+e_r\wh W(\beta_r)X^{\beta_r}
                           +o(X^{\beta_r}),\\
 H_2(X;W)&=X\mathcal P_1(u_r,v_r;W)
           +X^{\beta_r}\mathcal P_{\beta_r}(a_r',b_r';W)
                           +o(X^{\beta_r}),
\end{align*}
with $u_r>0$ and constants depending on the field and the local conditions. Secondary coefficients may vanish.
\end{conjecture}

These formulas group established cases with predictions for the remaining orders. In order three the indicated precision is available for the squarefree first moment in \cite{DIPP} and for the second in \eqref{hecke2}. The positivity assertion in \eqref{hector} uses further information about the field. For orders four and six, it is the possible refinement of the squarefree estimates beyond $3/4$ and $2/3$ that is at issue. A simple secondary pole in the first formula is consistent with the ideal average. The rational frequency sum responsible for \eqref{q4} is absent here.

For the natural power-free family define $H^{\rm pf}_j$ by replacing $\mu_K^2(\fa)$ in \eqref{HSF} with $\one_{\fp^r\nmid\fa\ \text{for all }\fp}$, retaining the same local data and taking no additional multiplicative weight. Here the height is $\N\fa$. The corresponding leading-order prediction for $r=3,4,6$ is
\[
 H^{\rm pf}_1(X;W)\sim c^{\rm pf}_r\wh W(1)X,\qquad
 H^{\rm pf}_2(X;W)\sim u^{\rm pf}_r\wh W(1)X\log X,
\]
with constants specific to the power-free average. For example, in the unrestricted count the local probability of avoiding $\fp$ is now
\[
 \left(1+(\N\fp)^{-1}+\cdots+(\N\fp)^{-(r-1)}\right)^{-1}.
\]
In the squarefree sum it is $(1+(\N\fp)^{-1})^{-1}$. A multiplicative weight changes the corresponding local polynomial again. The secondary terms obtained in \cite{DIPP} for weighted power-free second moments provide evidence for the exponents, but their coefficients cannot simply be inserted in the unweighted formula. With conductor ordering, even the expected leading powers of $\log X$ have to incorporate \eqref{heightsK}.

\subsection{Open questions}\label{last}

\emph{Does the rational sextic residue survive?}
The sieve in \eqref{rationalsieve} must be retained while the rational frequencies are summed. Determining the Laurent coefficients at $2/3$ after this step would decide whether the next term is a pure power, carries a logarithm, or vanishes.

\emph{Can the cubic and sextic absolute moments be distinguished at leading order?}
An error $o(X\log X)$ would suffice to compare the constants in \eqref{Apred}. The family counts agree. The predicted difference comes entirely from the nontrivial perfect powers among ratios of indices.

\emph{How much uniformity is needed to change the height?}
Passing from parameter norm to conductor norm in \eqref{powerfree} requires summing over $\fa_2,\ldots,\fa_{r-1}$ in new ranges. The cubic estimate \eqref{bilin} gives a model for the required dependence on these factors.

The transformations in Section~\ref{duality} make it possible to express each problem either as a sum over dual frequencies or through a functional equation. The outstanding issue in all three questions is the arithmetic of those frequencies after the prescribed average has been taken.

\end{document}